\documentclass[11pt,a4paper]{article}

\newcommand{\AuthorName}{Mingxuan Yin}
\newcommand{\AuthorEmail}{yinmx2024@mail.sustech.edu.cn}
\newcommand{\Affiliation}{Southern University of Science and Technology (SUSTech)}
\newcommand{\FullTitle}{Deterministic Truly Subquadratic Collinearity Testing with Algebraic Coordinates}
\newcommand{\DisplayTitle}{Deterministic Truly Subquadratic\\[.15em]Collinearity Testing with Algebraic Coordinates}

\newcommand{\crosspairs}{\mathcal E}
\newcommand{\listL}{\mathcal L}
\newcommand{\cand}{\mathcal J}
\newcommand{\OK}{\mathcal O_K}
\newcommand{\frp}{\mathfrak p}
\newcommand{\cont}{\mathfrak c}
\newcommand{\gideal}{\mathfrak g}
\newcommand{\Nm}{\mathrm N}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{lmodern}
\usepackage[top=27mm,bottom=27mm,left=26mm,right=26mm,headheight=15pt,headsep=8mm,footskip=14mm]{geometry}
\usepackage{microtype,enumitem,fancyhdr,booktabs}
\usepackage[bookmarksnumbered=true,pdfencoding=auto,hidelinks,pdfhighlight=/N,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={\AuthorName},pdftitle={\FullTitle},pdfsubject={Computational geometry and algorithms}}
\setlist[enumerate]{leftmargin=2.0em,itemsep=0.22em,topsep=0.4em,parsep=0pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\eps}{\varepsilon}
\newcommand{\tO}{\widetilde O}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\plog}{\operatorname{polylog}}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\hypersetup{bookmarksdepth=2}

\title{\bfseries\DisplayTitle}
\author{\AuthorName\\[.25em]
  \normalsize\Affiliation\\[.05em]
  \normalsize\href{mailto:\AuthorEmail}{\texttt{\AuthorEmail}}}
\date{}
\begin{document}
\maketitle
\vspace{-1.5em}
\begin{abstract}
We give a deterministic algorithm that finds three collinear points
among $n$ distinct points in the plane or certifies that none exist.
Each coordinate is specified by an integer polynomial of degree at
most $d$ with coefficients of absolute value at most $n^C$ and the
index of one of its real roots. For fixed $d$ and $C$, the worst-case
running time on a word RAM is $O_{d,C}(n^{2-\varepsilon})$ for an
explicit $\varepsilon=\varepsilon(d,C)>0$. The field generated by all
coordinates may have degree exponential in $n$.

For integer and rational points we construct a short list of coefficients
for linear dependences among homogeneous point coordinates. After testing
a set of exceptional pairs and handling points on curves of bounded degree,
we reduce the remaining search to one instance of integer 3SUM per fixed
three-coloring. Over a number field we replace gcds by ideals and recover
compatible coefficients by lattice enumeration. The list construction
uses a bound on pairs in small congruence classes and a deterministic
algorithm for processing polynomial evaluations in blocks.

For points from different fields we encode conjugate points by products
of linear forms. A test on the order of real roots distinguishes the
specified points from their conjugates. Two polynomial evaluations then
project the coefficient vectors to a common plane while preserving
collinearity.
\end{abstract}

\section{Introduction}\label{sec:intro}

In the planar collinearity problem, we ask whether a set of $n$ distinct
points in the plane contains three collinear points. A topological sweep
of the dual line arrangement solves the problem in $O(n^2)$
time~\cite{EG}. The problem is also one of the classical examples of
3SUM-hardness in computational geometry~\cite{GO}.

The reduction from 3SUM is particularly simple. Map each number $t$ to
$(t,t^3)$. For distinct $t_1,t_2,t_3$, the determinant testing collinearity
of the three images is
\[
 \det\begin{pmatrix}
  1&t_1&t_1^3\\
  1&t_2&t_2^3\\
  1&t_3&t_3^3
 \end{pmatrix}
 = (t_1+t_2+t_3)\prod_{1\le i<j\le3}(t_j-t_i).
\]
Thus planar collinearity testing subsumes 3SUM on distinct numbers.
The converse is less clear, since the determinant contains products of
coordinates from different points. Alman and Vassilevska
Williams~\cite[p.~11]{AVW} gave a truly subquadratic algorithm for 3SUM
and asked whether one can also find three collinear points in truly
subquadratic time.

\subsection{Main result}

We answer this question for algebraic coordinates of bounded degree
and logarithmic bit height. We call a running time \emph{truly
subquadratic} if it is $O(n^{2-\eps})$ for a constant $\eps>0$.

\begin{theorem}\label{th:alg}
For every pair of positive integers $d,C$ there is a constant
$\eps=\eps(d,C)>0$ with the following property. Let $P$ be a set of
$n$ distinct points in $\R^2$. Each coordinate is specified by a nonzero
polynomial in $\Z[X]$ of degree at most $d$ with coefficients of absolute
value at most $n^C$, together with the index of the coordinate among
its distinct real roots in increasing order. There is a deterministic
algorithm that finds three collinear points in $P$ or determines that
none exist in $O_{d,C}(n^{2-\eps})$ worst-case time on a word RAM with
$\Theta(\log n)$-bit words.
\end{theorem}

Table~\ref{tab:cases} gives explicit savings for three input models.
The first two bounds use the short gcd list proved in
Section~\ref{sec:listcost}. They avoid projection and subfield recursion.
The bounds are asymptotic and we make no claim of optimality.

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.4}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llc@{}}
\toprule
Input model & Saving $\eps$ in $O(n^{2-\eps})$ & Proof \\
\midrule
Integer coordinates & $2^{-1508}/C^5$ & Theorem~\ref{th:integer} \\
Rational coordinates & $2^{-1513}/C^5$ & Theorem~\ref{th:rational} \\
Algebraic coordinates & $2^{-1567}/\big((d!)^{102}d^{30}C^5\big)$ & Equation~\eqref{eq:explicit} \\
\bottomrule
\end{tabular*}
\caption{In the three rows, $n^C$ bounds the absolute values of the
integers, the numerators and denominators, and the coefficients of
the defining polynomials, respectively. In the last row $d$ bounds
the degree of each polynomial.}
\label{tab:cases}
\end{table}

The polynomial and the root index may differ for every coordinate.
We impose no bound on the degree of the field generated by the entire
input. Indeed, the square roots of $n$ distinct primes can generate a
field of degree $2^n$ even when the primes have $O(\log n)$ bits.
The algorithm also handles the three-color problem, in which each input
point has one of three colors and the triple must contain one point
of each color.

We charge for arithmetic on integers spanning more than one word.
On a real RAM with exact arithmetic, comparisons, and word operations,
the same result holds if the coordinates themselves are given and the
bounds in Theorem~\ref{th:alg} are promised. We recover a defining
polynomial and a root index in polylogarithmic time per coordinate
in Section~\ref{sec:real}.

\paragraph{Related work.}
Gajentaan and Overmars~\cite[Theorem~4.1]{GO} gave the reduction above.
Fischer~\cite{Fischer} discusses why conditional lower bounds obtained
via points on parallel lines do not directly apply to this reduction.
For points on a small number of constant-degree polynomial curves, Barba
et al.~\cite{BCC} obtained a logarithmic improvement over quadratic time
on the real RAM and a polynomial improvement in the algebraic decision
tree model. Aronov, Ezra and Sharir~\cite{AES} considered three sets of
points, two on parameterized curves and the third unrestricted. In their
setting, they gave an algebraic decision tree using $O(n^{28/15+\alpha})$
polynomial sign tests for every fixed $\alpha>0$.

This last problem arises naturally in our reduction. We give
a deterministic real RAM algorithm when the first two color classes
are each covered by a small number of convex chains
(Theorem~\ref{th:chains}). The bound includes both preprocessing and
all queries. No curves or chains need to be supplied in
Theorem~\ref{th:alg}.

\subsection{Overview of the algorithm}

\paragraph{Integer coordinates.}
Write $v_i=(x_i,y_i,1)^{\mathsf T}$. Three distinct points are
collinear if and only if their columns admit a relation
\[
                 a_1v_1+a_2v_2+a_3v_3=0,\qquad a_1a_2a_3\ne0.
\]
On a lattice line, order the points along a primitive direction.
The gaps between consecutive points, measured in steps of this
direction, are integers. The three pairwise distances in these units,
with appropriate signs, give the coefficients of the relation.
Each distance is the gcd of two coordinate differences and can be
computed from the opposite pair alone.

Computing the gcd for every pair would take quadratic time. We show
that a short list of integers suffices once we set aside two kinds of
pairs. We report some pairs explicitly and cover the others by groups
of points on curves. We multiply each column by every signed value
on the list. One call to 3SUM on the three lists for a fixed coloring finds
a witness whenever all three of its distances are covered and its
points have distinct colors.

\paragraph{Rational coordinates and a common number field.}
Clearing denominators separately at each point gives a primitive
integer column. The gcd of the three entries of a cross product now
plays the role of a lattice distance. Over a number field the entries
of a column need not have a gcd. We divide the ideal generated by the
minors by the product of the two ideals generated by the columns.
Write $\gideal_{ij}$ for the resulting ideal of the pair $i,j$.
We construct a short list of such ideals, with the same two types
of exceptions as in the integer case. For each point and each listed ideal we
compute a short list of possible scale factors by lattice enumeration.
The lists of a witness contain three compatible factors. Moreover,
any zero sum of scaled columns from the three colors gives a witness.
We can therefore combine all the candidates of each color and make a
single call to vector 3SUM for this colored instance.

\paragraph{Two points on a curve.}
For a fixed third point, slopes along a convex chain form a constant
number of monotone sequences. Partitioning two chains into blocks of
size $g$ leaves only $O(n/g+1)$ block pairs to test per target. A block
pair determines up to $g^2$ lines. We preprocess all blocks together
in $\tO(n^2/g^{1/8})$ time. We can then test whether any of the lines
of a given block pair contains the target in $\tO(g^{61/64})$ time.
We use the data structure for individual entries of a thin matrix
product from~\cite[Corollary~31]{AVW}.

\paragraph{Deterministic arithmetic.}
We reduce the required factorizations, comparisons of normal subfields,
and computations of rings of integers and prime ideals to fixed systems
of polynomial constraints on short integers. We encode a multiplication
of two $t$-bit integers by a Boolean tensor network with $O(t)$ edges.
Factoring each Fourier transform into two stages bounds the maximum
degree by $O(t^{5/6})$. The Boolean tensor contraction theorem of
OpenAI~\cite[Theorem~D.1]{OpenAI} then gives deterministic time
$n^{o(1)}$ for $t=O(\log n)$.

\paragraph{Constructing the ideal list.}
An ideal divides $\gideal_{ij}$ precisely when the two points agree
projectively modulo that ideal. A modulus with a large class accounts
for many pairs, and each pair has only $n^{o(1)}$ possible moduli.
To bound the number of pairs in small classes we estimate a determinant
of monomial evaluations on a sample of the points. We first analyze
prime ideal powers, then count how many factors can be deleted from a
modulus while leaving a large class. The sample is used only in the proof.

To find the relevant moduli, we construct a polynomial of small height
vanishing on each of several blocks of points. Evaluations on the other
blocks give integers with truly subquadratic total bit length. We group
their prime divisors by the records in which they occur and build a graph
connecting each required residue class. We factor the ideal norms on its edges,
all of which have $O(\log n)$ bits. The much longer integers obtained
from polynomial evaluation need only gcd computations and simultaneous
tests in residue rings.

\paragraph{From many fields to one.}
Consider a collinear triple $a,b,c$. If a line through a point and one
of its other conjugates contains a witness, we can find one by testing
$O_d(n)$ lines. Otherwise the line through $a,b$ contains exactly one
conjugate of $c$, namely $c$ itself. Hence every automorphism fixing
$a$ and $b$ also fixes $c$. We exploit this constraint at a node of a
recursion where the normal closures associated with the three points
intersect pairwise in the same field $F$.

For a point $a=(x,y)$, take the product $Q_a$ of the linear forms
$x'U+y'V+W$ over all its conjugates $(x',y')$ over $F$. We show that
$Q_a,Q_b,Q_c$ have the same degree and that their coefficient vectors
are collinear. The converse requires care. Replacing one input point
by a different real conjugate leaves the product unchanged and can
destroy collinearity. Restricting $Q_b$ and $Q_c$ to the dual line
of $a$ gives proportional binary forms. We need only compare the ranks
of the lines $ab$ and $ac$ among their real projective roots. This
comparison separates into two pair predicates.

The vectors of coefficients lie in a space of bounded dimension over
$F\cap\R$. Regard each vector as the coefficient list of a univariate
polynomial $P$. Evaluating $P$ at $B$ and $B^2$ for a sufficiently
large integer $B$ gives a planar point. We show that a single such map
preserves distinctness and collinearity in both directions.

\paragraph{Proof structure.}
Sections~\ref{sec:integer}--\ref{sec:local} give the three reductions
assuming the short lists. The geometric and arithmetic algorithms in
Sections~\ref{sec:chains}--\ref{sec:arithmetic} are independent of the
list construction. Sections~\ref{sec:heavy}--\ref{sec:rings} prove
Theorem~\ref{th:ideallist}, including its specialization to gcds in
Section~\ref{sec:listcost}. The reduction from several fields to one
occupies Sections~\ref{sec:many} and~\ref{sec:pencil}.
Section~\ref{sec:finalcost} combines the bounds and gives the
real RAM extension.

\paragraph{Notation.}
For $m\ge1$, let $[m]=\{1,\ldots,m\}$. We use $\tO$ to suppress
factors polynomial in $\log n$. We also use $n$ as a common upper
bound on the sizes of subproblems. All exponents
in the algorithms are fixed independently of $n$. We round thresholds
to integers when necessary. All asymptotic bounds hold for sufficiently
large $n$, and instances of bounded size can be solved by exhaustive search.

\section{Preliminaries and geometric subroutines}\label{sec:prelim}

\subsection{Color separation and prescribed pairs}
We reduce the uncolored problem to $O(\log^2 n)$ three-color instances.
For each choice of two bit positions of the input indices, we enumerate
all maps from the four possible bit patterns to three colors. Given any
three distinct indices, some bit separates one of them from the other two,
and another bit distinguishes those two. Hence some coloring realizes
any prescribed assignment of the three colors to these indices.

The geometric procedures below use fixed-complexity semialgebraic
predicates on a constant number of input records. On algebraic inputs
of bounded degree and logarithmic bit height, each such predicate can
be evaluated in $\plog n$ bit operations~\cite{BPR}. The field generated by
the records of one predicate has bounded degree even if the field
generated by the full input does not.

\begin{lemma}[Testing a prescribed set of pairs]\label{lem:pairs}
Given $n$ points and $m\le n^2$ pairs of distinct input points, we can
determine whether a listed pair extends to a collinear triple and report
such a triple in deterministic time $\tO(n\sqrt m+m+n)$. The same bound
holds with prescribed colors, and also for finding a line among $m$ given
lines that contains a point of each prescribed color.
\end{lemma}
\begin{proof}
Fix a coloring and the two colors of the pair. Each pair of these colors
defines a query line. We need to find a point of the third color on
one of the query lines. We handle vertical lines by sorting the points
by abscissa. For a nonvertical line $y=sx+b$, the point $(x_i,y_i)$
lies on the line if and only if the dual line $Y=x_iX-y_i$ contains
the query point $(s,-b)$.

Partition the dual lines into groups of at most
$k=\max\{1,\ceil{\sqrt m}\}$ lines. In each group we sweep the crossings
in increasing order of abscissa. We maintain the vertical order of the
lines in a persistent array indexed by rank. At a crossing we reorder
the incident lines by slope, processing all crossings at a given abscissa
before storing the order immediately to its right. A crossing of $r\ge2$
lines changes at most $r\le2\binom r2$ array positions. Since each pair
crosses at most once, there are $O(k^2)$ changes in a group. Path copying
in a balanced binary tree gives $\tO(k^2)$ construction time per group.

For each query, binary search selects the appropriate version of the
array. The resulting order is nondecreasing in height at the query
abscissa, even when the query lies at a crossing. A second binary search
therefore finds a line at the required height if one exists. Summing over
groups, the time is
\[
 \tO\big(nk+m(n/k+1)+n\big)=\tO(n\sqrt m+m+n).
\]
For prescribed query lines we mark the successful line indices
for each required color and intersect these sets. Keep one point of
each color on every successful line. The colors make the indices
distinct. For uncolored input we repeat the test over the separating
family, which costs only a polylogarithmic factor.
\end{proof}

\subsection{Collinearity on convex chains}

A \emph{convex chain} is a sequence of points that, in a suitable choice
of axes, has strictly increasing abscissas and monotone consecutive edge
slopes. We allow equal slopes and chains consisting of one point.
A bounded-degree plane curve can be decomposed into a constant number of
pieces on which the input points form convex chains
(Corollary~\ref{cor:curve}).

\begin{theorem}[Collinearity on convex chains]\label{th:chains}
There exist absolute constants $\eta,\sigma>0$ such that the following
holds. Let $A_1,A_2,A_3\subset\R^2$ be pairwise disjoint sets of at most
$n$ points each. Suppose that for $i=1,2$ we are given a cover of $A_i$
by at most $n^\eta$ convex chains. There is a deterministic algorithm that
finds a collinear triple in $A_1\times A_2\times A_3$, or determines that
none exists, in $O(n^{2-\sigma})$ time. There is no restriction on $A_3$.
The algorithm uses exact real arithmetic and comparisons in addition to
word operations. For coordinates represented as in Theorem~\ref{th:alg},
the same conclusion holds on the word RAM with the exponents
specified below.
\end{theorem}

We prove Theorem~\ref{th:chains} in Section~\ref{sec:chains}.
It will handle both points on curves and the following form of 3SUM.

\begin{corollary}[Integer vector 3SUM]\label{lem:vsum}
Let $D$ be a fixed positive integer. Given three lists of at most $n$ vectors in $\Z^D$
with entries of absolute value at most $n^{O(1)}$, we can deterministically
find a zero sum with one vector from each list or determine that none
exists in $O(n^{2-\sigma})$ time for some $\sigma>0$.
\end{corollary}
\begin{proof}
If any list is empty, return failure. Otherwise take a polynomially
bounded integer $Q>3\max_{w,j}|w_j|+1$ and put
$E(w)=\sum_{j=1}^D Q^{j-1}w_j$. Three encodings sum to zero precisely
when their vectors do. Indeed, reducing modulo $Q$ forces the first
coordinate sum to vanish, and division by $Q$ gives the result by
induction. Retain one index per distinct encoding in each list.
Use the three parallel lines of the GeomBase reduction
\cite[Theorem~3.2]{GO}, mapping the three lists respectively to
\[
            (2E(u),0),\qquad (2E(v),2),\qquad (-E(w),1).
\]
The third point lies on the line through the first two exactly when
$E(u)+E(v)+E(w)=0$. Each of the first two sets is a single convex chain
after sorting. Apply Theorem~\ref{th:chains}. Its proof in Section~\ref{sec:chains}
uses no 3SUM subroutine.
\end{proof}

\paragraph{Parameters for the reductions.}
Write $\sigma_1$ for a common saving in Theorem~\ref{th:chains} and
Corollary~\ref{lem:vsum}. The construction in
Section~\ref{sec:chaincost} permits
\begin{equation}\label{eq:choice}
 \eta=2^{-722},\qquad \sigma_1=2^{-720},\qquad \xi=2^{-724}.
\end{equation}
We will use lists of at most $n^\xi$ possible gcds or ideals.
Since $\xi<\min\{\eta/2,\sigma_1/4\}$, we can afford $O(n^\xi)$
chains per color, and a
3SUM instance of size $\tO(n^{1+\xi})$ takes time
$\tO(n^{(1+\xi)(2-\sigma_1)})=O(n^{2-\sigma_1/2})$.

\section{Integer coordinates}\label{sec:integer}

Let $p_i=(x_i,y_i)\in\Z^2$ and $v_i=(x_i,y_i,1)^{\mathsf T}$.
We first identify the coefficients needed for 3SUM. We then state
the list theorem in the form needed for both integer and rational
coordinates.

\subsection{The coefficients of a collinear triple}

For distinct points put
\[
                g_{ij}=\gcd(|x_i-x_j|,|y_i-y_j|).
\]
This is positive, including for horizontal and vertical pairs.
It is also the gcd of the three entries of $v_i\times v_j$. Indeed,
the first two entries are signed coordinate differences, and the
third is an integer linear combination of them.

\begin{lemma}\label{lem:gaps}
If $p_1,p_2,p_3$ are collinear with $p_2$ between the other two, then
\begin{equation}\label{eq:gaps}
                 g_{23}v_1-g_{31}v_2+g_{12}v_3=0 .
\end{equation}
\end{lemma}
\begin{proof}
Take $u=(p_3-p_1)/g_{31}$. The coordinates of $u$ are coprime,
so there is an integer linear functional taking value one on $u$.
Applying it to $p_2-p_1$ shows that $p_2=p_1+ku$ for an integer
$0<k<g_{31}$. Thus $g_{12}=k$ and $g_{23}=g_{31}-k$.
Substitution gives~\eqref{eq:gaps}.
\end{proof}

For example, the points $(0,0),(2,3),(8,12)$ have successive gaps
$1,3$. Their homogeneous columns satisfy $3v_1-4v_2+v_3=0$.
The coefficient of each column can therefore be found from the
other two points, even though we do not know which point is in the
middle. We will allow both signs for every coefficient.

\subsection{A short list of gcds}

An integer column $v_i=(X_i,Y_i,Z_i)^{\mathsf T}$ with $Z_i>0$ represents
the point $(X_i/Z_i,Y_i/Z_i)$. It is \emph{primitive} if its entries
have gcd one. For any two such columns representing distinct points,
write $g_{ij}$ for the positive gcd of the entries of $v_i\times v_j$.
This agrees with the preceding definition when $Z_i=Z_j=1$.

\begin{proposition}[List of gcds]\label{prop:gcd}
Let $A\ge1$ be a fixed integer. Suppose $n$ distinct points are given
by primitive columns with entries of absolute value at most $n^A$.
For fixed rational $0<\xi\le1/8$, put
\begin{equation}\label{eq:gcdcost}
                    \delta_{\Z}=\frac{\xi^2}{2^{58}A^5}.
\end{equation}
In deterministic time $O(n^{2-\delta_{\Z}})$ we can compute
\begin{enumerate}[label=\textup{(\roman*)}]
\item a list $L$ of at most $n^\xi$ positive integers at most $n^{2A+2}$,
\item a set $\crosspairs$ of at most $n^{2-\delta_{\Z}}$ pairs, and
\item at most $n^\xi$ disjoint groups of points, each on a specified
curve of bounded degree and logarithmic bit height.
\end{enumerate}
If $\{i,j\}\notin\crosspairs$ and $i,j$ belong to no common group,
then $g_{ij}\in L$.
\end{proposition}

We prove Proposition~\ref{prop:gcd} in Section~\ref{sec:listcost}
by specializing the ideal list theorem to $\Z$. For integer points
the congruence underlying the construction is especially simple.
An integer $m>0$ divides $g_{ij}$ exactly when
$p_i\equiv p_j\pmod m$ in both coordinates. A residue class can
therefore account for many pairs without specifying them individually.

\subsection{One vector 3SUM instance per coloring}

\begin{theorem}[Integer coordinates]\label{th:integer}
Fix a positive integer $C$. For $n$ distinct integer points given
by coordinates of absolute value
at most $n^C$, the problem in Theorem~\ref{th:alg} can be solved
deterministically with saving $\eps_{\Z}=2^{-1508}/C^5$.
\end{theorem}
\begin{proof}
Take $A=C$ and use~\eqref{eq:choice} in Proposition~\ref{prop:gcd}.
Compute $L,\crosspairs$ and the curve groups once. For each coloring
of Section~\ref{sec:prelim}, look for a witness, i.e., a collinear
triple with one point of each color. We use three searches.

\emph{Exceptional pairs.} Test the pairs in $\crosspairs$ by
Lemma~\ref{lem:pairs}, requiring three distinct colors.

\emph{Points on curves.} Let $U$ be the
union of the groups. For each choice of two colors restrict those
colors to $U$ and leave the third unrestricted. Each restricted
color is covered by $O(n^\xi)$ convex chains by
Corollary~\ref{cor:curve}. Theorem~\ref{th:chains} thus detects
every witness with two points in a common group.

\emph{Remaining triples.} For each color $r$ form the list
\begin{equation}\label{eq:integerpool}
 B_r=\{s g v_i:\ p_i\text{ has color }r,\ g\in L,\ s\in\{-1,1\}\}.
\end{equation}
Keep an originating index for each vector. Apply
Corollary~\ref{lem:vsum} once to the three lists for this coloring.
Keep different colorings separate so that three selected entries
always come from three distinct indices. For any witness missed by the
first two searches, all three gcds belong to $L$. Lemma~\ref{lem:gaps}
supplies a zero sum because both signs are available, regardless of
which point is in the middle. Conversely, a zero sum is a dependence
among three distinct columns with nonzero coefficients. It certifies
collinearity even if the multipliers came from unrelated pairs.

\emph{Running time.} Constructing the chain covers costs
$\tO(n^{1+\xi})$ even by one scan
per group. Each list has at most $2n^{1+\xi}$ entries of logarithmic
bit height. Including colorings, the running time is
\begin{equation}\label{eq:integercost}
 \tO\big(n^{2-\delta_{\Z}}+n^{2-\delta_{\Z}/2}
        +n^{2-\sigma_1}+n^{(1+\xi)(2-\sigma_1)}+n^{1+\xi}\big).
\end{equation}
The term $n^{2-\delta_{\Z}/2}$ comes from $n\sqrt{|\crosspairs|}$.
Since $\delta_{\Z}<\sigma_1$, this term has the largest exponent.
Using half its saving to absorb logarithmic factors gives
\begin{equation}\label{eq:int-exp}
  \eps_{\Z}=\frac{\delta_{\Z}}4
    =\frac{\xi^2}{2^{60}C^5}
    =\frac{2^{-1508}}{C^5}.
\end{equation}
\end{proof}

\section{Rational coordinates}\label{sec:rational}

For rational points a common denominator for the entire input may
have $\Omega(n)$ bits. Instead we clear the denominators of each point
separately. The last coordinates of the resulting columns may differ,
so the affine gaps of Lemma~\ref{lem:gaps} no longer give the required
coefficients. The cross products determine the coefficients up to sign.

\begin{lemma}[Primitive columns]\label{lem:primitive}
Let $v_1,v_2,v_3$ be primitive integer columns representing distinct
points, with positive last entries. The points are collinear if and
only if there are signs $s_1,s_2,s_3\in\{-1,1\}$ such that
\[
             s_1g_{23}v_1+s_2g_{31}v_2+s_3g_{12}v_3=0 .
\]
\end{lemma}
\begin{proof}
For collinear points the columns span a plane through the origin.
Choose a primitive integer normal $u=(v_1\times v_2)/g_{12}$.
There is a vector $w\in\Z^3$ with $w^{\mathsf T}u=1$.
For cyclic $(i,j,k)$ the vector $v_j\times v_k$ is parallel to $u$
and nonzero, so
\[
 v_j\times v_k=a_i u,\qquad a_i=w^{\mathsf T}(v_j\times v_k)\in\Z,
 \qquad |a_i|=g_{jk}.
\]
Writing $V=[v_1\ v_2\ v_3]$, the cyclic cross products are the
transposed rows of $\operatorname{adj}(V)$. Thus
$\operatorname{adj}(V)=(a_1,a_2,a_3)^{\mathsf T}u^{\mathsf T}$.
Since $V\operatorname{adj}(V)=0$ and $u\ne0$, we obtain
$\sum_i a_i v_i=0$. The reverse implication follows from linear
dependence.
\end{proof}

\begin{theorem}[Rational coordinates]\label{th:rational}
Fix a positive integer $C$. Suppose every coordinate is given as
a ratio of integers of absolute value
at most $n^C$. There is a deterministic algorithm for the problem
in Theorem~\ref{th:alg} with saving $\eps_{\Q}=2^{-1513}/C^5$.
\end{theorem}
\begin{proof}
Write a point as $(a/b,c/d)$ with $b,d>0$. Divide the column
$(ad,bc,bd)^{\mathsf T}$ by the gcd of its entries. Its entries
now have absolute value at most $n^{2C}$ and its last entry is
positive. This takes $\tO(n)$ time over all points, even when the
input fractions are unreduced.

Apply Proposition~\ref{prop:gcd} with $A=2C$. Use the original
affine points for the prescribed-pair and convex-chain tests. For
each fixed coloring form~\eqref{eq:integerpool} from the primitive
homogeneous columns. For a witness missed by the geometric tests,
all three opposite gcds belong to $L$, so Lemma~\ref{lem:primitive}
supplies a zero sum. Conversely, any zero sum is a dependence among
three distinct columns with nonzero coefficients. Dividing each
column by its positive last coordinate preserves dependence and
recovers the original affine points.

The bound~\eqref{eq:integercost} applies with $A=2C$ in
\eqref{eq:gcdcost}. Only the height exponent changes. Thus
\begin{equation}\label{eq:rat-exp}
 \eps_{\Q}=\frac{\xi^2}{2^{60}(2C)^5}
           =\frac{\eps_{\Z}}{32}
           =\frac{2^{-1513}}{C^5}.
\end{equation}
\end{proof}

\section{Algebraic coordinates in one number field}\label{sec:local}

We now generalize the algorithm of Section~\ref{sec:rational}.
All coordinates in this section lie in one field $K\subseteq\R$,
which may vary from instance to instance. Write $\OK$ for its ring
of integers. We keep the homogeneous columns and replace each gcd by
an ideal. Two issues arise. A column may have no primitive integral
representative, and the ideals of the three opposite pairs need not
be principal. We address these issues by local normalization and
a simultaneous choice of short lattice vectors, respectively.

We use the arithmetic algorithms proved in
Section~\ref{sec:arithmetic}. A fractional ideal is called \emph{short}
if it has a lattice basis with $O(\log n)$-bit rational coordinates in
the computed integral basis. In fixed degree, sums, products and inverses
of a bounded number of short ideals are short. Once the integral basis
is available these operations take polylogarithmic time.

\begin{theorem}[Collinearity over one number field]\label{th:field}
Fix a positive integer $e$ and constants $A_0,A\ge1$. Let $K\subseteq\R$
be a number field of degree $e$, specified by an integral primitive
element, its monic minimal polynomial with coefficients of absolute value
at most $n^{A_0}$, and a choice of real embedding. Let $P$ be a set of
at most $n$ distinct points partitioned into three colors. Each point is
given by a homogeneous column $v_i=(X_i,Y_i,Z_i)^{\mathsf T}\in\OK^3$
such that $Z_i>0$ in the specified embedding and every conjugate of every
entry has absolute value at most $n^A$. The entries are given by reduced
rational coefficients in the power basis of the specified element.
For some $\sigma=\sigma(e,A_0,A)>0$,
a deterministic algorithm finds a collinear triple with one point of each
color or determines that none exists in $O(n^{2-\sigma})$ worst-case time.
\end{theorem}
For integers $E\ge e$ and $A\ge1$ and $\xi$ as in~\eqref{eq:choice},
we may take
\begin{equation}\label{eq:singlecost}
               \sigma=\frac{\xi^2}{2^{60}E^9 A^5}.
\end{equation}
One may round $A$ up when it is not integral. The uniformity in
$e\le E$ will allow us to apply the theorem at every node of the
recursion in Section~\ref{sec:many}.

\subsection{Projective congruence and the ideal list}

Fix the specified real embedding of $K$. Other embeddings may be complex.
Write $\mathcal O=\OK$, denote by $(z_1,\ldots,z_s)$ the ideal generated
by the displayed elements, and let $\Nm$ be the absolute ideal norm.
For nonzero integral ideals we write $I\mid J$ if $J\subseteq I$.
For distinct indices $i,j$ define
\begin{equation}\label{eq:ideals}
 \cont_i=(X_i,Y_i,Z_i),\qquad
 \gideal_{ij}=\big((v_i\times v_j)_1,(v_i\times v_j)_2,
                         (v_i\times v_j)_3\big)(\cont_i\cont_j)^{-1}.
\end{equation}
Every minor belongs to $\cont_i\cont_j$, so $\gideal_{ij}$ is a nonzero
integral ideal. Rescaling either column by a nonzero field element leaves
it unchanged. No generator for $\cont_i$ has to be chosen.
Because $\cont_i\cont_j\subseteq\mathcal O$, every nonzero component
of the cross product generates a principal ideal contained in
$\gideal_{ij}$. Taking norms gives
\begin{equation}\label{eq:norm}
 1\le\Nm(\gideal_{ij})\le n^B,\qquad B=e(2A+2).
\end{equation}

Define $i\sim_I j$ by $I\mid\gideal_{ij}$ for distinct points, and include
the diagonal. At each prime ideal $\frp$, divide each column in the local
discrete valuation ring by the common power of a uniformizer in its three
coordinates. A resulting column has a unit coordinate. For $I=\frp^a$,
the condition says precisely that these primitive local columns agree up
to a unit modulo $\frp^a$. Thus the relation is transitive, also for
general ideals by taking the intersection over their prime powers.

To implement the normalization, take a $\Z$-basis $b_{i1},\ldots,b_{ie}$
of $\cont_i^{-1}$. The columns $b_{ij}v_i$ are integral, and all their
components together generate the unit ideal. At each prime at least one
of these columns is primitive there. Choose any such column, normalize its
first unit coordinate, and reduce modulo the desired power. The choice
does not affect the key since two locally primitive representatives
differ by a local unit. All the representatives have polynomially bounded
conjugates by Section~\ref{sec:arithmetic}.

\begin{theorem}[List of coefficient ideals]\label{th:ideallist}
Fix $e,A_0,A$ as in Theorem~\ref{th:field} and $0<\xi<1$.
There is a $\delta=\delta(e,A_0,A,\xi)>0$ such that, on the input of
that theorem, a deterministic algorithm constructs the following objects
in $O(n^{2-\delta})$ worst-case time.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A set $\listL$ of at most $n^\xi$ nonzero integral ideals of norm
at most $n^B$.
\item A set $\crosspairs$ of at most $n^{2-\delta}$ unordered pairs of
input indices.
\item At most $n^\xi$ disjoint subsets of the input, each with an
irreducible equation over $K$ for a curve containing it. The degrees
and coefficient
height exponents are bounded in terms of $e,A_0,A$ alone.
\end{enumerate}
For every pair $\{i,j\}$ outside $\crosspairs$ whose points do not lie
in a common subset in~\textup{(iii)}, we have $\gideal_{ij}\in\listL$.
\end{theorem}

For $E\ge e$ and $A$ as in~\eqref{eq:singlecost} and any fixed
rational $0<\xi\le1/8$, we will show that we may take
\begin{equation}\label{eq:listcost}
                 \delta=\frac{\xi^2}{2^{58}E^9 A^5}.
\end{equation}
For larger or irrational $\xi$, using any smaller positive rational
at most $1/8$ suffices for the existence assertion.
We prove Theorem~\ref{th:ideallist} in
Sections~\ref{sec:heavy}--\ref{sec:rings}. The algorithm does not
have to associate a list entry with each covered pair. This distinction
matters because the list may cover $\Theta(n^2)$ pairs.

\subsection{Recovering compatible coefficients}\label{sec:vectors}

Theorem~\ref{th:ideallist} supplies ideals, whereas a 3SUM instance
requires elements of $K$. An ideal need not be principal, and even a
principal ideal can have infinitely many generators. We exploit the
fact that multiplying all three coefficients in a linear dependence
by the same nonzero scalar preserves the dependence. The next lemma
constructs the three lists independently and guarantees a common
choice of this scalar.

\begin{lemma}[Compatible short vectors]\label{lem:weighted}
Fix $H>0$. For a short nonzero fractional ideal $I$ of $K$ one can form
a list $\mathcal S(I)\subset I\setminus\{0\}$ of
$O_{H,e}((1+\log n)^e)$ elements of logarithmic bit height in polylogarithmic
time given the integral basis. Suppose
\[
 I_j=a_j J\quad(1\le j\le3),\qquad
 n^{-H}\le|\sigma(a_j)|\le n^H
\]
for a common nonzero fractional ideal $J$, nonzero $a_j\in K$, and every
embedding $\sigma:K\hookrightarrow\C$. Then for a common $z\in J\setminus\{0\}$
we have $a_jz\in\mathcal S(I_j)$ for all $j$. Neither $J$ nor the $a_j$
are needed to construct the lists.
\end{lemma}
\begin{proof}
Independently for each embedding take weights $w_\sigma$ among powers of
two with integral exponents of absolute value at most $\ceil{H\log_2 n}+1$.
For the norm
\[
 \|x\|_w^2=\sum_{\sigma:K\hookrightarrow\C}
                   w_\sigma^2|\sigma(x)|^2
\]
we include all nonzero $x\in I$ with $\|x\|_w$ at most twice the
minimum nonzero length, and take the union over all weight choices.
For each choice a packing argument with disjoint balls of half the
minimum radius bounds the number of such vectors by a constant depending
only on $e$.

We detail the enumeration. Represent each complex embedding by its real
and imaginary parts. The resulting weighted real basis matrix $A$ has
$e$ columns. Its largest singular value and the reciprocal of its
smallest singular value are polynomially bounded. Indeed the integral
embedding matrix and its inverse have polynomial bounds, as do the
rational change of basis for $I$, its inverse, and the weights and their
reciprocals. We can find a rational approximation $\widetilde A$ with
$O(\log n)$ bits per entry satisfying
\[
 \tfrac12\|Au\|_2\le\|\widetilde A u\|_2\le2\|Au\|_2
                         \qquad(u\in\R^e).
\]
It suffices to make the operator norm of the error at most half the
smallest singular value. Alternatively, we can test the corresponding
Gram matrix inequalities exactly and double the precision as needed.

Clear the common denominator and apply LLL~\cite{LLL} to the approximate
basis. In the approximate norm enumerate the vectors of length at most
eight times the length of the first reduced basis vector. This includes
all vectors of true length at most twice the true minimum. In fixed
dimension every Gram--Schmidt length of a reduced basis is at least
a constant times the length of the first vector. Back substitution
therefore tries only a constant number of integers at each coordinate.
We compare the original weighted lengths exactly to filter the list.
The singular value bounds imply that the enumerated integer coefficients
are polynomially bounded in the original basis. Thus the list entries
have $O(\log n)$-bit coordinates and the total time is polylogarithmic.

Take $z$ to be any shortest nonzero vector of $J$ for the unweighted
embedding norm. For each $j$ choose weights satisfying
$1\le w_\sigma|\sigma(a_j)|\le2$. For every $y\in J$,
\[
 \|y\|\le\|a_j y\|_w\le2\|y\|.
\]
In particular $a_j z$ is within twice the weighted minimum of $I_j$.
The same unweighted $z$ works for all three lists.
\end{proof}

\subsection{Reduction to vector 3SUM}

\begin{proof}[Proof of Theorem~\ref{th:field} assuming Theorem~\ref{th:ideallist}]
Let $v_1,v_2,v_3$ be a witness. The three cyclic cross products are
parallel and nonzero. Choose a common nonzero coordinate, and denote its
three values in $v_2\times v_3,v_3\times v_1,v_1\times v_2$ by
$a_1,a_2,a_3$, respectively. The cofactor identity gives
\begin{equation}\label{eq:fieldrelation}
 a_1v_1+a_2v_2+a_3v_3=0 .
\end{equation}
Each $a_i$ is a nonzero algebraic integer with all conjugates bounded by
$2n^{2A}$. Its absolute field norm is at least one, so
$|\sigma(a_i)|\ge (2n^{2A})^{-(e-1)}$ for every embedding.
Thus $H=e(2A+1)$ suffices in Lemma~\ref{lem:weighted}.

Write the cross products as $a_i u$ with the chosen coordinate of $u$
equal to one. Let $\mathfrak u$ be the fractional ideal generated by the
components of $u$. For cyclic $(i,j,k)$ define
\begin{equation}\label{eq:commonJ}
 I_i=\gideal_{jk}\cont_i^{-1}
     =a_i\,\frac{\mathfrak u}{\cont_1\cont_2\cont_3}.
\end{equation}
The fractional ideal $J=\mathfrak u/(\cont_1\cont_2\cont_3)$ is the
same for all three indices. This is why the definition of $\gideal_{jk}$
removes the contents of $v_j,v_k$ and~\eqref{eq:commonJ} removes the
content of $v_i$.

\emph{Algorithm.}
Compute an integral basis by Lemma~\ref{lem:ring} and construct
$\listL,\crosspairs$ and the curve groups of
Theorem~\ref{th:ideallist}. Test $\crosspairs$ by Lemma~\ref{lem:pairs}.
Let $U$ be the union of all the curve groups. For each of the three
choices of two colors, restrict those two colors to $U$ and leave the
third unrestricted. Apply Theorem~\ref{th:chains} to these sets, using
the chains of Corollary~\ref{cor:curve}. This covers every triple with
two points in one group. A triple found using points from different
groups is equally valid.

For a point $p$ write $v_p$ for its column and $\cont_p$ for its content.
For each color $i$ form one list
\begin{equation}\label{eq:pooled}
 B_i=\bigcup_{p\text{ of color }i}\ 
      \bigcup_{G\in\listL}
           \{b v_p:b\in\mathcal S(G\cont_p^{-1})\}.
\end{equation}
Keep an originating index for each entry. Since $b\cont_p\subseteq
G\subseteq\mathcal O$, each entry is integral. Expressing its three
coordinates in the integral basis gives a vector in $\Z^{3e}$ with
$O(\log n)$ bits per coordinate. Apply Corollary~\ref{lem:vsum} once
to $B_1,B_2,B_3$.

\emph{Correctness.}
For any remaining witness the three opposite ideals
$\gideal_{23},\gideal_{31},\gideal_{12}$ are all in $\listL$.
By~\eqref{eq:commonJ} and Lemma~\ref{lem:weighted}, the lists
contain $za_1v_1,za_2v_2,za_3v_3$ for a common $z\ne0$.
Their sum vanishes by~\eqref{eq:fieldrelation}. Conversely, any zero
sum in~\eqref{eq:pooled} certifies a dependence with nonzero coefficients
among three distinct original columns. It is immaterial which ideals
produced these coefficients. This is why we can combine all choices
of $G$ before searching for a zero sum. For primitive columns over
$\Z$, taking both signs of each positive generator recovers the
simpler lists in~\eqref{eq:integerpool}.

\emph{Running time.}
Use $(\eta,\sigma_1,\xi)$ from~\eqref{eq:choice}
and take $\delta$ from~\eqref{eq:listcost}. The bounds on the degrees
of the curves are independent of $\xi$. Each restricted color is covered by
$O(n^\xi)\le n^\eta$ chains. Computing the chains takes
$\tO(n^{1+\xi})$ time even if we scan all points for each group.
The three lists have total length $\tO(n^{1+\xi})$ and can be built
in the same time bound. The total worst-case time is
\[
 n^{2-\delta/2+o(1)}+
 \tO\big(n^{2-\sigma_1}+n^{(1+\xi)(2-\sigma_1)}\big).
\]
As $\xi<\sigma_1/4$, the last exponent is less than $2-\sigma_1/2$.
Also $\delta<\sigma_1$. Taking $\sigma=\delta/4$ absorbs the
subpolynomial factors and proves~\eqref{eq:singlecost}.
\end{proof}

\section{Two convex chains and an unrestricted query point}\label{sec:chains}

We prove Theorem~\ref{th:chains} without invoking a 3SUM algorithm.
Put $\tau=2^{-715}$, $g=\ceil{n^\tau}$ and $\eta=\tau/128$.
We split each chain into blocks of $g$ consecutive points, allowing
a shorter final block. A pair of blocks from the first two colors
determines at most $g^2$ lines. We first bound the number of block pairs
needed for a query point of the third color. We then reduce incidence
testing for a block pair to counting comparisons between its lines.
A thin matrix product data structure will answer each count in
$\tO(g^{61/64})$ time, with total preprocessing time $\tO(n^2/g^{1/8})$.

\subsection{Selecting block pairs by slope}\label{sec:select}

Shear the entire input by $(x,y)\mapsto(x+uy,y)$ to make the abscissas
distinct. It suffices to choose $u$ greater than the horizontal span divided
by the smallest positive ordinate gap, obtained by sorting. Equal ordinates
already have distinct abscissas. If all ordinates agree take $u=0$.
For bounded-height algebraic numbers the gap is at least $n^{-O(1)}$ by
root separation. The shear can be a polynomially bounded integer in that
case. If a point occurs on several chains of its color, we assign it
to one of them. Every subsequence of a convex chain is a convex chain,
and all its points are on the boundary of its convex hull. After the
shear, split each boundary into upper and lower chains with disjoint
vertex lists. Keep a collinear set in sorted order as one chain. Reading
the covers, removing repeated memberships and forming these chains takes
$\tO(n^{1+\eta})$ time, since the covers have at most $2n^{1+\eta}$
memberships. Partition the chains into consecutive blocks once.

Fix a target $c=(x_0,y_0)\in A_3$. A pair from $A_1\times A_2$
extends $c$ to a collinear triple precisely when the two slopes from
$c$ agree.
On each chain $p_i=(x_i,y_i)$ in increasing abscissa, write $d_i$ for
the edge slope from $p_i$ to $p_{i+1}$ and $s_i=(y_i-y_0)/(x_i-x_0)$.
Split at $x_0$. On either side put $h_i=(x_i-x_0)d_i-(y_i-y_0)$. Then
\[
 s_{i+1}-s_i=\frac{(x_{i+1}-x_i)h_i}{(x_i-x_0)(x_{i+1}-x_0)},\qquad
 h_{i+1}-h_i=(x_{i+1}-x_0)(d_{i+1}-d_i).
\]
Hence $h_i$ is monotone on that side and its sign determines the change
in $s_i$. Binary searches find the sign change and any interval of
zeros. Replace each constant run of slopes by one of its vertices as a
singleton piece. This retains every attainable slope.
The remaining vertices form a constant number of strictly monotone pieces.

For the target $c$, truncate the original blocks at the ends of the monotone
pieces and reverse decreasing pieces. Within one piece the slope intervals of the
blocks are disjoint and ordered. Merge two interval sequences, advancing
the smaller right endpoint, to report all overlapping block pairs.
Advance both sequences on equal right endpoints. Every common
slope is covered. A truncated block can be restored to its
full size for point location since all its points are valid candidates.
For two chains of lengths $m_1,m_2$ this costs $O((m_1+m_2)/g+1)$ after
finding the pieces.

Let $h$ bound the number of chains of each color after splitting. Summing
over pairs of chains gives $O(hn/g+h^2)$ block pairs per target, since
each chain length occurs at most $h$ times. Locating the monotone pieces
for all targets costs $O(nh\log n)$. The selected pairs refer to
the original blocks, so preprocessing is independent of $c$.

\subsection{Searching an implicit order}\label{sec:search}
For each selected pair of blocks we will search two implicit tables,
one of crossings and one of lines. We first give the search procedure
common to both. The entries have labels in $[L]$, where $L=g^{O(1)}$.
For a fixed pair of blocks, some labels may be invalid. The valid labels
have a total order $\preceq$ that can depend on the blocks and a constant
number of auxiliary labels. The numerical order on $[L]$ may bear
no relation to $\preceq$. Each comparison in $\preceq$ and each
validity test will use only a constant number of specified positions
in each block.

Maintain an open interval in $\preceq$, with sentinels allowed at
either end. Write $A$ for the set of its valid labels. For a numerical
interval $J\subseteq[L]$, consider the counts
\[
 C(J)=|A\cap J|,\qquad
 W(J)=\#\{(u,t,v)\in A^3:t\in J,\ u\preceq t\preceq v\}.
\]
Repetitions are allowed. Each summand for a fixed triple tests validity,
membership and order using only the triple, the two endpoints and the
auxiliary labels. Invalid labels contribute zero. We call a choice of
count, endpoints, auxiliary labels and $J$ a \emph{rule}. A rule can
be evaluated for any pair of blocks. It uses no target coordinates.

\begin{lemma}[Search by counting triples]\label{lem:search}
Suppose the keys of the valid entries are nondecreasing in $\preceq$.
Given an external target, we can find an entry with equal key or, if
none exists, its predecessor using $O(\log^2 g)$ queries for $C(J)$
and $W(J)$ and $O(\log g)$ direct comparisons with the target. We
report if there is no predecessor.
\end{lemma}
\begin{proof}
Start with the entire order. At each step query $s=C([L])$, stopping
when $s=0$.
A candidate of local rank $j$ contributes $j(s+1-j)$ to $W([L])$.
For $s>0$ the average contribution is $\binom{s+2}{3}/s=(s+1)(s+2)/6$.
Bisect $J$, starting at $[L]$, keeping a half with positive count and
maximum $W/C$ by integer cross multiplication. The average cannot decrease.
After $O(\log g)$ bisections the remaining label therefore has
$\min\{j,s+1-j\}\ge(s+2)/6$, since each factor is at most $s+1$.
Comparing its key with the target either finds equality or leaves at
most $5s/6$ candidates after updating the corresponding endpoint.
After $O(\log g)$ rounds we have found equality or the interval is
empty. In the latter case the lower endpoint, if finite, is the predecessor.
\end{proof}

\subsection{Point location in a block arrangement}

Fix a block from each of the first two colors. Index their nonvertical
connecting lines by pairs of positions $t$, and write
$\ell_t(x)=m_tx+b_t$. Labels using absent positions in short blocks are
invalid. Given $c=(x_0,y_0)$, perform two searches.
\begin{enumerate}
\item For every unordered pair of nonparallel lines, the event
$x_{t,u}=(b_u-b_t)/(m_t-m_u)$ is a valid entry. Sort implicitly by
abscissa, breaking ties by labels. Search the at most $g^4$ events
for $x_0$. On equality keep a matching event. Otherwise keep the
predecessor, using $-\infty$ if none exists. Denote its value by $x_*$.
\item Order the at most $g^2$ lines by height at $x_*$, then by increasing
slope and then by label. At $-\infty$ order by decreasing slope, increasing
intercept and label. Search for $y_0$ using the actual values $\ell_t(x_0)$.
\end{enumerate}
The second order agrees with the vertical order immediately to the
right of $x_*$. If $x_*=x_0$, the heights at $x_0$ are nondecreasing
in this order. Otherwise no crossing occurs between $x_*$ and $x_0$,
and the same conclusion holds. The tie rules cover both parallel and
coincident lines. Thus the two searches satisfy Lemma~\ref{lem:search},
and equality in the second search identifies a collinear triple.

All comparisons defining the orders are signs of rational expressions
in a constant number of block entries with nonzero denominators. These
are bounded-complexity semialgebraic tests. The second search uses only
the label of the selected event or a sentinel for $-\infty$. The target
coordinates occur only in direct key comparisons.

\paragraph{Number of rules and variables.}
Use just the numerical intervals in the fixed bisection tree of
Lemma~\ref{lem:search}. A table with $L$ labels has at most $2L$
such intervals. For the event table $L\le g^4$, and the two open
endpoints and one numerical interval give $O(g^{12})$ rules. For the
line table $L\le g^2$, with an additional $O(g^4)$ choices of an
event, giving $O(g^{10})$ rules. These counts include both types
of query and sentinels. Each rule has at most $g^{12}$ summands, for
$O(g^{24})$ occurrences in total.

An event summand uses at most five event labels, hence ten connecting
lines. A line summand uses at most five lines and the two lines of the
selected event. For fixed row point $(x,y)$ and column point $(X,Y)$,
the slope and intercept have numerators $Y-y,yX-xY$ and common
denominator $X-x$. Each is affine in the column variables before
division. Event abscissas are ratios of polynomials of column degree
at most two. Comparing two events or comparing two heights at an
event needs signs of degree at most four, testing denominator signs
separately. This includes slope ties and parallelism. Padding is
tested by separate validity bits. A lift with all nonconstant monomials
of degree at most four in twenty variables and ten validity bits has
dimension at most $\binom{24}{4}-1+10<11000$.

For the degree bound on a height comparison, write the lines as
$\ell_i(x)=(a_i x+b_i)/c_i$ and the selected event as $P/Q$.
The sign test on the numerator uses
$(a_i c_j-a_j c_i)P+(b_i c_j-b_j c_i)Q$, of degree at most four.
Sentinels use separate rules. If an endpoint or auxiliary event is invalid for a block pair, we
set the rule to zero on that pair. Invalid summation indices simply
contribute zero to their own summands.
The search uses only valid endpoints and valid auxiliary events.

\subsection{A deterministic partition for sign tests}\label{sec:rectcost}

\begin{lemma}[Partition into simplices]\label{lem:cut}
Fix the dimension $D$. Let $\mathcal F$ be a multiset of $H\ge1$ affine
hyperplanes in $\R^D$, let $B$ be a bounded box, and let $R\ge2$ be an
integer. There is a partition of $B$ into $\poly(R,\log(2H))$ relatively
open simplices of dimensions $0$ through $D$ such that on each simplex at
most $O(H/R)$ defining affine forms take more than one sign. We can
construct the partition and the list of these forms for each simplex
deterministically in $H\poly(R,\log(2H))$ time. If each coefficient and
box endpoint is given by a fixed-size algebraic expression in numbers
represented as in Theorem~\ref{th:alg}, the bit overhead is polylogarithmic.
\end{lemma}
\begin{proof}
A hyperplane \emph{conflicts} with a relatively open simplex if its
defining form takes more than one sign there. This happens precisely when
the form takes strictly opposite signs at two vertices of the closure.
In particular, a hyperplane containing the simplex does not conflict with
it. This criterion lets us enumerate, for any $m$ hyperplanes,
a family of $m^{O(1)}$ subsets containing every possible conflict list.
We enumerate the sign vectors of all faces of the arrangement clipped
to $B$. For every tuple of at most $D+1$ such vectors we include the set
of coordinates at which both strict signs occur. To obtain the sign
vectors in polynomial time, it suffices to enumerate vertices by solving
systems of $D$ supporting equations and to evaluate the forms at the
centroids of affinely independent tuples of at most $D+1$ vertices.
Every face contains such a centroid in its relative interior.
Keep the signs of the box constraints when identifying faces, so that
faces on different parts of the boundary remain distinct. Only the
original hyperplanes enter the frequency counts.

Pad to a power of two by repeating each hyperplane at most once. On a
balanced binary tree of height $h$, set
\[
 \Delta=\frac{1}{4R(h+1)},\qquad m=\ceil{C_0\Delta^{-4}}
\]
for a sufficiently large dimension-dependent constant $C_0$. Repeat
each leaf $m$ times. Merge two samples of size $m$ into a sample of
size $m$ that changes every enumerated frequency by at most $\Delta$.
Under independent sampling with replacement, the expected number of bad
subsets is at most $(2m)^{O(1)}2\exp(-2m\Delta^2)<1$ by Hoeffding's
inequality~\cite{Hoeffding}. Choose successive draws by minimizing the conditional
expectation of that number. The remaining counts are binomial, and all
probabilities are exact rationals of polynomial bit length in $m$. This
gives a deterministic polynomial-time merge.

Equal child sizes imply an additive frequency error of at most $\Delta$
per level. Triangulate every face of the root arrangement clipped to the
box, using a consistent vertex ordering. Each relatively open simplex has
zero conflict frequency in that sample, hence $O(1/R)$ in the original
family, accounting for padding. Scan the hyperplanes to form the lists.
In fixed dimension all arrangement and triangulation work is polynomial
in the sample size. Vertices can be specified by a constant number of
input hyperplanes or box faces, avoiding arithmetic in fields generated by
the whole sample.
\end{proof}

\begin{corollary}[Pair predicates]\label{cor:pair}
For two lists of at most $n$ records of constant dimension and a fixed
finite-valued semialgebraic predicate of bounded complexity, their
Cartesian product can be partitioned into $(R\log n)^{O(1)}$ monochromatic
rectangles and $O(n^2/R)$ individual exceptional pairs. The time is
$n(R\log n)^{O(1)}+\tO(n^2/R)$.
\end{corollary}
\begin{proof}
Lift the column records to vectors of the monomials in the column
variables occurring in the sign tests. Each row now determines a constant
number of affine forms. We evaluate constant forms directly and apply
Lemma~\ref{lem:cut} to the remaining forms in a box containing the lifted
columns. For each simplex, a row with no conflicting form gives the same
predicate value on all columns in the simplex. Grouping these rows by
value gives the monochromatic rectangles. Each column has $O(n/R)$
remaining rows, which we enumerate explicitly. The use of relatively
open simplices ensures that this argument also accounts for equality.
\end{proof}

\paragraph{Dependence on dimension.}
If the column lift in Corollary~\ref{cor:pair} has dimension $D\ge1$,
we may bound the number of rectangles by $\tO(R^{p(D)})$ and the time
by $\tO(nR^{p(D)}+n^2/R)$, where
\[
                       p(D)=16(D+1)^3+100 .
\]
To see this, use the sample size $m=\tO(R^4)$ in Lemma~\ref{lem:cut}.
From $2m$ hyperplanes, including the fixed number of box facets in the
bounds, we enumerate $O_D(m^D)$ candidate vertices. Tuples of at most
$D+1$ vertices give $O_D(m^{D(D+1)})$ sign vectors by taking centroids.
Tuples of at most $D+1$ such vectors suffice for the conflict sets,
giving $O_D(m^{D(D+1)^2})$ candidates.

For each conflict set and each trial draw in a merge, the remaining
binomial tail has denominator $(2m)^j$ for $j\le m$ remaining draws.
It can be evaluated by summing at most $m+1$ terms using direct integer
arithmetic on $O_D(m\log(2m))$ bits. Even recomputing the powers and
binomial coefficients for all $O(m^2)$ trials costs $O_D(m^{12})$
per set, up to logarithms. The common denominator also covers the
sum over sets. At the root, deduplicate the face sign vectors by sorting.
A pulling triangulation can be formed from the face incidences by
recursively coning to facets. There are at most $D+1$ faces in a strictly
nested chain. Even scanning the full face list at each extension and
testing all pairs of faces for incidence stays within
$O_D(m^{4(D+1)^3+20})$ operations. Scanning the original lists for
each simplex contributes a further factor $O(n)$. Substituting $m$
gives the asserted loose bound. Algebraic predicates use a fixed
number of inputs, with polylogarithmic bit overhead.

\subsection{Preprocessing the counts}\label{sec:chaincost}

\begin{lemma}[Queries on pairs of blocks]\label{lem:oracle}
For the blocks of Section~\ref{sec:select}, we can preprocess all rules
of the two searches in deterministic time $\tO(n^2/g^{1/8})$.
A count for any rule and pair of blocks then takes $\tO(g^{61/64})$ time.
\end{lemma}
\begin{proof}
Let $h=\ceil{2n^\eta}$. The number of blocks per color is at most
$n/g+h\le 2n/g$ for sufficiently large $n$. Pad each block list to
$N=\ceil{2n/g}$ with empty blocks. Use the blocks of $A_1$ as rows
and those of $A_2$ as columns. We build one matrix product per rule.

\paragraph{From comparisons to matrices.}
Fix a rule and one of its summands. The summand specifies which
positions to read in every row block and every column block. Apply
Corollary~\ref{cor:pair} to the resulting two lists of constant-dimensional
records with $R=g^{24}$. Each rectangle on which the summand is one
contributes the outer product of its row and column indicators.
Evaluate exceptional pairs directly and store their contributions,
summed by rule and block pair, in a sorted dictionary. A missing
dictionary entry has value zero.

For each rule, use one inner index for each true rectangle of each
summand. Put its two indicators in the corresponding column of the
left matrix and row of the right matrix. The product entry plus the
dictionary value is exactly the requested count. The number of indices
per rule is at most $\tO(g^{12}R^{p(11000)})$. Set
\[
                a=2^{51},\qquad D_{\rm in}=g^a .
\]
Since $24p(11000)+12<a$, the extra power of $g$ absorbs all logarithms
for sufficiently large $n$. Pad each product with zeros to dimensions
$N\times D_{\rm in}$ and $D_{\rm in}\times N$. All entries are bits.
Over $O(g^{12})$ rules and $O(g^{24})$ summands in total, forming the
matrices and the dictionary takes
\[
 \tO\big(g^{12}N g^a+g^{24}N^2/R\big)
       =\tO\big(ng^{a+11}+n^2/g^2\big).
\]

\paragraph{Access to product entries.}
We use the following tradeoff of Alman and Vassilevska Williams
\cite[Corollary~31]{AVW}.
For any $c>10$ and $0<\vartheta<0.9$, let
\[
 \mathcal H(x)=-x\log x-(1-x)\log(1-x),\qquad
 q=\frac{\mathcal H(\vartheta)+\vartheta\log 9}{\log 4},\qquad
 \Gamma=\frac{\vartheta\log((c-1)/9)}{\log 4}.
\]
For $2\le d\le N^r$ with $r=1/(3c)$, their deterministic data structure
takes $O(N^2\log^2 d/d^\Gamma)$ time to construct and returns any entry
of the product in $O(d^q\log d)$ time. Indeed, the upper limit on $r$
in~\cite[Eq.~(11)]{AVW} is
\[
 \frac{\log 4}{c\log 10-\tfrac c2\mathcal H(1/c)-(c-1)\log 3+\Gamma\log4}.
\]
The denominator is positive by $\mathcal H(1/c)\le\log 2$ and less
than $c\log 10+\log c<3c\log4$. Our choice is therefore strictly
admissible.
Here $d=D_{\rm in}$. Choose $\vartheta=2^{-56}$ and $c=2^{660}$.
Since $3ca\tau=3/16<1-\tau$, we have $g^a\le N^{1/(3c)}$ for
sufficiently large $n$, including rounding. The entropy bound
$\mathcal H(x)\le x\log(\mathrm e/x)$, together with $9\mathrm e<32$
and $(2^{660}-1)/9>2^{655}$, gives
\begin{equation}\label{eq:tradebounds}
    aq<\frac{a(56+5)}{2^{57}}=\frac{61}{64},
    \qquad
    a\Gamma>\frac{655a}{2^{57}}=\frac{655}{64}>10+\frac18 .
\end{equation}
The total preprocessing time for all products is therefore
\[
 \tO\big(g^{12}N^2/g^{a\Gamma}\big)=\tO(n^2/g^{1/8}).
\]
This absorbs matrix construction and dictionary costs since
$(a+11+1/8)\tau<1$. Each query makes one product query and one
dictionary lookup, taking $\tO(g^{61/64})$ time.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:chains}]
For each target use Section~\ref{sec:select} to find the block pairs
to test. On each such pair the two searches use $O(\log^2 g)$ counts
by Lemma~\ref{lem:search}. By Lemma~\ref{lem:oracle}, with
$h=\ceil{2n^\eta}$ the total time including the chain covers is
\[
 \tO\left(n^2/g^{1/8}+nh+
          n(hn/g+h^2)g^{61/64}\right)
 =\tO\left(n^2/g^{1/8}+n^2/g^{5/128}+ng^{31/32}\right).
\]
Here $h=O(g^{1/128})$. The second term saves $5\tau/128>\tau/32$
in the exponent of $n$, and both other terms save more. This leaves
room for polylogarithmic factors. We may take
$\sigma_1=\tau/32=2^{-720}$ and $\eta=\tau/128=2^{-722}$ as in
\eqref{eq:choice}. On algebraic inputs each sign test involves only
a bounded number of original coordinates, including those used to
specify simplex vertices and the shear. Its bit cost is polylogarithmic.
\end{proof}

\subsection{Applications to curves and convex layers}
\begin{corollary}\label{cor:curve}
Theorem~\ref{th:chains} applies when the first two sets lie on specified
bounded-degree plane curves, which may coincide. It also gives a truly
subquadratic uncolored real algorithm when at most $n^\eta$ convex hull
layers suffice after deleting at most $n^{1-\nu}$ marked points, for fixed
$\nu>0$ and sufficiently small $\eta>0$.
\end{corollary}
\begin{proof}
After removing repeated factors, a curve of fixed degree decomposes into
a constant number of isolated points, linear pieces, and graphs on which
the second derivative has
constant sign. Apply real algebraic decomposition~\cite{BPR} at the vertical
critical points, singularities and changes of curvature, treating linear
components separately. Each piece gives a chain. For algebraic inputs
with short descriptions all tests have polylogarithmic bit cost.
For arbitrary real coefficients, membership of input points in the pieces
can be determined by fixed-size sign tests through quantifier elimination,
using an ordered cell description. For the second assertion test each
marked point by slope sorting. Compute successive hulls, reporting a
triple immediately if a hull edge contains three points. The remaining
layers split into upper and lower chains in total time
$O(n^{1+\eta}\log n)$. Color separation preserves the chain property on
subsequences. The same procedure with the first two colors restricted to
the outer layers detects any triple using two of their points.
\end{proof}

\section{Polynomial constraints on short integers}\label{sec:short}

We will need to factor integers, identify equal normal subfields, and
compute rings of integers and prime ideals. The following lemma handles
all four tasks. Throughout the paper a \emph{short integer} has
$O(\log n)$ bits. This distinction matters because some intermediate
integers in Section~\ref{sec:ideal} are substantially longer.

\begin{lemma}[Bounded integer feasibility]\label{lem:feas}
Let $\Phi$ be a Boolean combination of polynomial equalities,
inequalities, and congruences modulo given positive integers. Use a
Boolean formula of bounded size and explicit coefficient lists. Fix
bounds on the number of variables and the polynomial degrees. The
variables range over bounded integer intervals. For $t\ge2$ suppose
all coefficients, moduli, and interval endpoints have $O(t)$ bits.
We can deterministically decide whether $\Phi$ has
a solution and, if so, find one in
\[
                  2^{O(t/\sqrt{\log t})}\poly(t)
\]
bit operations. In particular the cost is $n^{o(1)}$ for $t=O(\log n)$.
\end{lemma}

We use the following special case of the Boolean tensor contraction
theorem. A Boolean tensor network consists of a bipartite multigraph
$G$ and a function $T_v$ on the bits incident to each vertex $v$.
The incident edges have an order, so parallel edges specify distinct
arguments. In our application all functions take values in $\{0,1\}$.
For an edge assignment $x$, write $x_{\delta(v)}$ for its restriction
to the edges incident to $v$.

\begin{theorem}[Boolean tensor contraction {\cite[Theorem~D.1]{OpenAI}}]\label{th:tensor}
For an integer $s\ge2$, suppose $G$ has $O(s)$ edges, maximum
degree at most $\ceil{s^{9/10}}$,
and $s^{O(1)}$ vertices. Suppose also that the description of the
network has length $s^{O(1)}$ and that given $v$ and a local assignment
we can evaluate $T_v$ uniformly in $\poly(s)$ time. For an integer
$1\le P=O(s)$, we can deterministically compute
\[
         \sum_{x\in\{0,1\}^{E(G)}}\prod_{v\in V(G)}
                         T_v(x_{\delta(v)})\pmod{2^P}
\]
in $2^{O(s/\sqrt{\log s})}\poly(s)$ bit operations.
\end{theorem}

In the notation of the cited theorem, take $P_0=P$ and $\ell=1$,
so the coefficient ring is $\Z/2^P\Z$. Its time bound is
$(s+\mathcal L)^{O(1)}2^{O(s/\sqrt{\log s})}$ for total description
length $\mathcal L$. The allowed local time and space bounds are
$(s+\mathcal L)^b 2^{A s^{9/10}}$ and $(s+\mathcal L)^b$, respectively,
for fixed positive $A,b$. Polynomial-time entry evaluation meets both
bounds for suitable constants. The local functions can thus be given
by algorithms that evaluate one entry on demand.

\subsection{A linear number of edges for multiplication}

\begin{lemma}\label{lem:mult}
Multiplication of two unsigned $t$-bit integers admits a network
of Boolean constraints with $O(t)$ bit wires and maximum degree
$O(t^{5/6})$, counting the input and output ports. The network and
each local entry can be computed in polynomial time in $t$. For
fixed inputs there is a unique satisfying extension to the internal
bits and the $2t$ product bits.
\end{lemma}
\begin{proof}
Choose $D$ to be the smallest power of four at least
$\max\{4,t^{1/3}\}$. Write $D=q^2$ and put
\[
              K=D/2,\qquad b=\ceil{t/K},\qquad B=2^b.
\]
Write each input in base $B$ with $K$ digits and pad it with zeros
to length $D$. Fix all input bits above position $t-1$ to zero.
Let $H$ be the least power of two at least
$\max\{D,2b+\ceil{\log_2 K}+2\}$. Then $D\mid H$ and
$H=\Theta(t^{2/3})$. We work over the ring
\[
          R=\Z/(2^H+1)\Z,\qquad \omega=2^{2H/D}\in R .
\]

\paragraph{Exact convolution.}
We have $\omega^D=1$, $\omega^{D/2}=-1$, and $D$ is a unit in $R$.
For $0<j<D$, write $j=2^u v$ with $v$ odd. Shifting $k$ cyclically
by $D/2^{u+1}$ negates every summand of $\sum_{k=0}^{D-1}\omega^{jk}$.
As $2$ is a unit, this sum is zero. Thus the inverse transform uses
$\omega^{-1}$ and a factor of $D^{-1}$. Two forward transforms,
componentwise multiplication, and an inverse transform compute the
ordinary convolution of the digit sequences, since $2K-2<D$. Each
coefficient $c_i$ satisfies
\[
                    0\le c_i\le K(B-1)^2<2^H+1.
\]
Consequently its canonical residue is the exact integer coefficient.

\paragraph{Realizing a transform.}
Represent each ring element by $H+1$ bits, rejecting encodings outside
$[0,2^H]$. Write both indices in base $q$. For $0\le k_0,k_1<q$,
\begin{equation}\label{eq:transform}
 \widehat a_{k_0+qk_1}
 =\sum_{j_0=0}^{q-1}(\omega^q)^{j_0k_1}\omega^{j_0k_0}
       \left(\sum_{j_1=0}^{q-1}(\omega^q)^{j_1k_0}a_{j_0+qj_1}\right).
\end{equation}
For each $j_0$ a first-stage vertex reads $q$ ring elements and checks
the $q$ inner sums, one for each $k_0$. For each $k_0$ a second-stage
vertex reads the corresponding inner sums and checks all $q$ outputs
indexed by $k_1$. Each vertex checks its defining equations by ordinary
polynomial-time arithmetic. The inverse transform has the same form with
the scaling factor included at the last stage. Each componentwise
product is checked at one vertex.

In particular, the inner sum for $(j_0,k_0)$ is sent once, as $H+1$
parallel bit wires, from vertex $j_0$ of the first stage to vertex
$k_0$ of the second. Its uses at different $k_1$ occur inside the
second vertex.

\paragraph{Carries and size.}
A chain of vertices converts the coefficients to the product digits
$z_i$ by imposing
\[
 c_i+u_i=z_i+B u_{i+1}\quad(0\le i<D),\qquad
 u_0=u_D=0,\qquad 0\le z_i<B,\quad 0\le u_i<KB .
\]
Use $b+\log_2 K$ bits for each nonnegative carry. Since
$c_i+u_i<K(B-1)^2+KB\le KB^2$, Euclidean division determines the
next carry and digit uniquely within the stated bounds. Multiplying
by $B^i$ and summing shows that $u_D$ is the quotient of the product
by $B^D$. It vanishes because $2t\le bD$. The bits beyond the first
$2t$ output bits are zero.

Each transform stage has $q$ vertices with $O(qH)$ incident bits per
vertex. The componentwise products and the carry chain each require
$O(DH)$ bits in total. The network thus has $O(DH)=O(t)$ edges and
maximum degree $O(qH)=O(t^{5/6})$. Canonical encodings and the
transform and carry equations uniquely determine every intermediate
value. When we assemble the network, subdivision of a wire by a
binary equality check preserves that uniqueness.
\end{proof}

\subsection{From arithmetic constraints to counting}

\begin{proof}[Proof of Lemma~\ref{lem:feas}]
Use fixed-width sign and magnitude with a unique encoding of zero.
For each variable impose both interval bounds. Check addition, subtraction
and comparisons with linear chains of constant-size Boolean gates.
Use equality trees to route all occurrences of a bit, so that each wire
has two endpoints. An unconstrained end can be closed by a unary tensor
that accepts either bit. Constants and the final truth bit are pinned.
For multiplication, use Lemma~\ref{lem:mult} on magnitudes and check the
sign separately, including the zero case.

For a congruence reduce the difference $w$ of the two sides by imposing
$w=hp+r$ and $0\le r<p$ for its given modulus $p>0$. Allow a signed
quotient $h$. Use the bit $[r=0]$ as the truth value of the atom, so
negations and disjunctions work without any assumption that the
congruence holds. A fixed number of monomials of bounded degree on
$O(t)$-bit inputs have $O(t)$-bit values. Also $|h|\le |w|+1$.
Take widths from these bounds and check products and sums at full width.
No equality is tested after truncating a significant bit. We use a
bounded number of multipliers. A satisfying assignment to the edge bits
therefore exists exactly when the original formula has a solution.

\paragraph{Application of the contraction theorem.}
Subdivide every bit wire once by a binary equality tensor. The original
vertices and the new equality vertices form a bipartition. Each new
edge carries a single bit, and the two occurrences of a subdivided bit
must agree. Write $m$ for
the edge count \emph{after} subdivision. For fixed constants $c_1,c_2$
we have $m\le c_1t$ and maximum degree at most $c_2t^{5/6}$.
Take an integer $s=\lceil K_*t\rceil$ with
$K_*\ge\max\{2,c_1+1,c_2^{10/9}\}$. Then $m+1\le s$ and the maximum
degree is at most $s^{9/10}$. The network has $O(t)$ vertices.
Ordered port lists, gate types, indices and binary constants have total
description length $\mathcal L=\poly(t)$. Given any local assignment,
including an invalid encoding, one uniform algorithm computes its
entry in polynomial time and space. This includes a transform vertex,
which checks $O(q^2)$ ring operations without tabulating its truth table.

Apply Theorem~\ref{th:tensor} with $P=m+1$. In the notation of
\cite[Theorem~D.1]{OpenAI} we may take the edge and precision
constant $C=1$ since $m+1\le s$ and $\ell=1$. The odd modulus in
Lemma~\ref{lem:mult} is used only inside local checks. The tensor entries
are zero or one in $\Z/2^P\Z$. The integer count lies in $[0,2^m]$,
so the least nonnegative residue is the count itself. In a feasible
instance, successively pin each variable bit to zero if feasibility is
preserved and to one otherwise. Modify a local check on an existing
wire for each pin. These $O(t)$ further contractions preserve all size
bounds. Since $s=\Theta(t)$, the total time is as claimed.
\end{proof}

\begin{corollary}[Integer factorization]\label{cor:factor}
We can factor any positive $O(\log n)$-bit integer deterministically
in $n^{o(1)}$ bit operations.
\end{corollary}
\begin{proof}
Return the empty factorization for $N=1$. For $N\ge2$ solve
$XY=N$ with $2\le X,Y<N$. If no such pair exists,
$N$ is prime. Otherwise recurse on $X$ and $Y$. An integer of $t$ bits
has at most $t$ prime factors with multiplicity. Thus the recursion
has $O(t)$ nodes and Lemma~\ref{lem:feas} gives the bound.
\end{proof}

\paragraph{Cost at logarithmic bit length.}
For each fixed $B_0$ and $t\le B_0\log_2 n$, the bound in
Lemma~\ref{lem:feas} is
$n^{O_{B_0}(1/\sqrt{\log\log n})+o(1)}$ with the formula bounds fixed.
The calls in Sections~\ref{sec:arithmetic}, \ref{sec:ideal}
and~\ref{sec:rings} are on short inputs. In particular, the long records
in~\eqref{eq:budget} are never factored.

\section{Deterministic arithmetic in number fields}\label{sec:arithmetic}

We regard all fields as embedded subfields of $\C$. A conjugate of a point
is the image of its two coordinates under a \emph{single} embedding of
their joint field. Independent choices of coordinate roots need not give
conjugate points. A short description of a field consists of the
monic minimal polynomial of an integral primitive element, of bounded
degree and with $O(\log n)$-bit coefficients, together with the index
of the chosen root in a fixed ordering of the complex roots.

\paragraph{Height and cost.}
We use minimal polynomials and isolation data for algebraic numbers.
Fixed-size arithmetic, root isolation, comparisons of real and imaginary
parts, linear algebra, and factorization of fixed-degree polynomials
over a bounded-degree field take polynomial time in the bit length
\cite{BPR,CG} and~\cite[Section~2.9]{Lenstra}. A bounded number
of composita, embeddings and
fixed-size field operations preserve logarithmic bit height by resultants,
root bounds and bounds on minors. To choose an integral primitive element
one may clear denominators, then try bounded integer combinations of the
generators avoiding the finitely many hyperplanes on which two embeddings
agree. A grid with side length larger than the number of hyperplanes
suffices. In a bounded-degree normal field, factor the minimal
polynomial over the field to enumerate all automorphisms by their
images of the generator. Enumerate the subgroups and solve for
their fixed spaces. Normal subgroups give the normal subfields.
All group sizes here are bounded in terms of the degree.

Let $E=\Q(\omega)$ be a field of degree $e$ with a short description,
let $f$ be the monic minimal polynomial of $\omega$, and set
$M=|\operatorname{disc} f|$. The discriminant-index formula gives
\begin{equation}\label{eq:power}
                M\mathcal O_E\subseteq\Z[\omega]\subseteq\mathcal O_E.
\end{equation}
The power-basis embedding matrix has polynomially bounded entries and
determinant of absolute value $\sqrt M$. Its inverse has polynomially
bounded entries by the cofactor formula. Thus an algebraic integer
$\beta\in E$ with polynomially bounded conjugates can be written as
\begin{equation}\label{eq:coords}
        \beta=M^{-1}\sum_{i=0}^{e-1} a_i\omega^i,\qquad
        a_i\in\Z,\qquad |a_i|\le n^{O(1)}.
\end{equation}
All constants in these estimates follow from $e$ and the coefficient
bound for $f$.

\subsection{Recognizing equal normal subfields}

The recursion in Section~\ref{sec:many} groups fields obtained from
different points. A test of equality for a single pair would leave
quadratically many comparisons. We instead compute one key per field.

\begin{lemma}[A key for normal subfields]\label{lem:key}
For a normal extension $E/\Q$ with a short description we can compute
a key of $O(\log n)$ bits deterministically in $n^{o(1)}$ time.
Two keys agree if and only if the fields are equal as subfields of $\C$.
\end{lemma}
\begin{proof}
Among the monic minimal polynomials of integral primitive elements
of $E$, minimize first the maximum absolute coefficient and then the
coefficient vector in a fixed lexicographic order. Use the resulting
polynomial as the key. If $E$ is normal, the minimal polynomial of
any primitive element has splitting field exactly $E$ inside $\C$.
Thus equality of the keys implies equality of the embedded fields.
The converse follows from the definition.

The polynomial $f$ is a candidate, so we need only consider monic
polynomials $g$ of degree $e$ with height at most that of $f$. All
conjugates of a root are then polynomially bounded. Use as unknowns
the $e$ lower coefficients of $g$ and the integers $a_i$ in
\eqref{eq:coords}. Put $R=1+\|f\|_\infty$, where the norm denotes
coefficient height. Both $\omega$ and any such $\beta$ have all conjugates
bounded by $R$. The cofactor bound for the inverse embedding matrix
gives the explicit search box $|a_i|\le M e!R^{(e-1)^2+1}$.
Impose $g(\beta)=0$ and require
$1,\beta,\ldots,\beta^{e-1}$ to be linearly independent over $\Q$.
The latter condition is the nonvanishing of the determinant of their
power-basis coordinates. It ensures that $\beta$ generates $E$ and
that $g$ is its minimal polynomial. Monicity makes $\beta$ integral.

Expanding in the power basis, reducing modulo $f$ and clearing
denominators give a bounded number of polynomial constraints of bounded
degree on short integers. First binary search with a height upper
bound. Then fix each successive coefficient by binary searching a
one-sided upper bound with the previous coefficients fixed. These
tests are monotone and use $O_e(\log n)$ calls to Lemma~\ref{lem:feas}.
\end{proof}

\subsection{Computing the ring of integers}

\begin{lemma}\label{lem:ring}
Given a short description of $E$, we can deterministically compute an
integral basis of $\mathcal O_E$ in $n^{o(1)}$ time. Its power-basis
coordinates have $O(\log n)$ bits.
\end{lemma}
\begin{proof}
Start with the additive lattice $L=\Z[\omega]$. Maintain
$\Z[\omega]\subseteq L\subseteq\mathcal O_E$. For a $\Z$-basis
$b_1,\ldots,b_e$ of $L$ we search for
\begin{equation}\label{eq:enlarge}
 \alpha=M^{-1}\sum_{i=1}^e a_i b_i\in\mathcal O_E,\qquad
 a_i\in\Z,\quad 0\le a_i<M,\quad (a_1,\ldots,a_e)\ne0 .
\end{equation}
Every solution lies outside $L$. Conversely, if $\beta\in\mathcal O_E
\setminus L$, then $M\beta\in L$ by~\eqref{eq:power}. Reducing its
coefficients in the basis of $L$ modulo $M$ gives a solution.

An element is integral if and only if the characteristic polynomial
of multiplication by that element on $E$ has integer coefficients.
Indeed, the eigenvalues for an integral element are algebraic integers,
and the characteristic polynomial is rational. Conversely, a monic
integral characteristic polynomial annihilates the element. Let
$a=(a_1,\ldots,a_e)^{\mathsf T}$ and let $U$ have columns equal to
the power coordinates of $Mb_i$. The power coordinates
of $\alpha$ are $Ua/M^2$, so its multiplication matrix is $N(a)/M^2$
for an integral matrix $N(a)$ of linear forms. Write
\[
 \det(XI-N(a))=X^e+\sum_{j=1}^e c_j(a)X^{e-j}.
\]
Integrality is exactly the conjunction $c_j(a)\equiv0\bmod M^{2j}$
for $1\le j\le e$. These are bounded-degree tests on short integers
by the lattice invariant below. They give an instance of
Lemma~\ref{lem:feas} even when $L$ is only an additive lattice.

On success $Ua/M\in\Z^e$ by~\eqref{eq:power}. Adjoin this column
to the basis of $ML$ and recompute Hermite normal form, thereby
replacing $L$ by $L+\Z\alpha$. The remaining index
$[\mathcal O_E:L]$ decreases by a factor of at least two, and its
initial value is at most $M$. At every iteration we store $ML$ in
Hermite normal form in the power basis. It lies between $M\Z^e$ and
$\Z^e$, so the basis entries have $O(\log n)$ bits. There are
$O(\log n)$ iterations, and the first failure certifies $L=\mathcal O_E$.
When $M=1$ the initial lattice is already the ring of integers.
\end{proof}

The resulting embedding matrix and its inverse have polynomially
bounded entries. Thus for integral elements, having polynomially bounded
conjugates is equivalent to having $O(\log n)$-bit integral-basis
coordinates, with a possible change of constants. We describe fractional
ideals by rational lattices in this basis. We use Hermite normal form after clearing the denominators of
a basis and dividing the result by the same denominator to represent
short ideals canonically. Ideal sums,
products, intersections, containment, norms, and inverses use rational
linear algebra and integer normal forms in fixed dimension. In particular,
$x\in I^{-1}$ if and only if $xb\in\mathcal O_E$ for every basis element
$b$ of $I$. A fixed number of these operations preserves the bit bound.

\subsection{Factoring ideals of polynomially bounded norm}

\begin{lemma}\label{lem:factorideal}
Let $E$ have a short description. Given an integral basis with
$O(\log n)$-bit power coordinates, as in Lemma~\ref{lem:ring}, and
a short rational prime $p$, we can list all prime ideals above $p$
deterministically in $n^{o(1)}$ time. In the same
time bound we can factor any nonzero integral ideal of polynomially
bounded norm given in Hermite normal form.
\end{lemma}
\begin{proof}
The prime ideals above $p$ are the inverse images of the maximal ideals
of the $e$-dimensional $\F_p$-algebra $A=\mathcal O_E/p\mathcal O_E$.
Compute its multiplication table in the integral basis. Given the
maximal ideals found so far, try dimensions $e-1,e-2,\ldots,0$ in that
order. For each dimension, seek a subspace $U$ of that dimension which
is closed under multiplication by every basis element of $A$ and is
not contained in any previously listed maximal ideal.

A solution of the largest feasible dimension is maximal. Any proper
ideal strictly containing it would still satisfy all the exclusions
and would have larger dimension. Every unlisted maximal ideal satisfies
the exclusions, so failure in all dimensions certifies completeness.
By the Chinese remainder theorem, the number of distinct maximal
ideals is at most $e$, since their residue fields are nonzero and their
product is a quotient of $A$.

Write $U$ as the column space of an $e\times j$ matrix $B$ with
entries in $\{0,\ldots,p-1\}$. Require rank $j$ and, for each basis
multiplication matrix $A_i$, rank $j$ of $[B\mid A_iB]$. For each
previous maximal ideal with basis matrix $V$, require
$\operatorname{rank}[V\mid B]>\operatorname{rank} V$. Test these ranks
by minors modulo $p$. This includes $j=0$, with the empty basis
spanning the zero ideal. With at most $e$ exclusions, all counts and
degrees are bounded in terms of $e$ alone. The integral multiplication
table has short entries by the basis bounds, so Lemma~\ref{lem:feas}
applies in $n^{o(1)}$ time per search. Restart at $e-1$ after each
success. Lifting the columns and adjoining $p\mathcal O_E$ gives
the inverse image. No reducedness hypothesis on $A$ is needed.

For an ideal $I$ of polynomially bounded norm, factor its absolute norm
by Corollary~\ref{cor:factor}. For each resulting rational prime $p$,
list the prime ideals above it. The exponent of $\frp$ is the largest
$a$ with $I\subseteq\frp^a$. If the test succeeds then
$\Nm(\frp)^a\le\Nm(I)$. At the first failure the norm is at most
$\Nm(I)\,p^e$, still polynomially bounded. Thus $O(\log n)$ tests
per prime ideal suffice, and storing every power in Hermite normal
form keeps the entries short. The unit ideal gives the empty list.
\end{proof}

\section{Curves containing many input points}\label{sec:heavy}

We prove Theorem~\ref{th:ideallist} in four steps. First we set
aside groups on curves of bounded degree and control the zeros of
higher-degree polynomials on the remaining points. This allows us
to count exceptional pairs in Section~\ref{sec:count}. We then
construct records that detect relevant prime divisors in
Section~\ref{sec:ideal}. Section~\ref{sec:rings} recovers the residue
classes from these records and constructs the list.

Fix $e,A_0,A,\xi$ and
$B=e(2A+2)$ as in Section~\ref{sec:local}. Choose constants in the
following order.
\begin{equation}\label{eq:pars}
 \begin{gathered}
 D=\ceil{64e^2(A+1)},\qquad k_0=\binom{D+2}{2},
 \qquad 0<\kappa<1/(4e^3),\\
 T=\floor{n^\kappa},\qquad K_0=\ceil{2B/\kappa}+4,\qquad
 0<\mu<\min\{1/20,\xi/[20(K_0+1)]\},\\
 0<\rho<\min\{\mu/10,1/(100k_0)\},\qquad
 \gamma=\rho/4,\qquad \zeta=\rho/10 .
 \end{gathered}
\end{equation}
We use rational exponents satisfying the strict inequalities. In
particular $3\zeta<1/(8e)$. A plane curve is \emph{heavy} if it is
defined by an irreducible polynomial over $K$ of degree at most $D$
and contains at least $n^{1-\rho}$ input points. We identify equations
that differ by a nonzero scalar.

\subsection{Finding the heavy curves}

\begin{lemma}\label{lem:curves}
There are fewer than $\ceil{2n^\rho}$ heavy curves. We can find
equations for them and all their incidences with the input in
$n^{1+(2k_0+3)\rho+o(1)}$ deterministic time. The coefficients can be
taken in $\mathcal O$ with polynomially bounded conjugates, with the
height exponent independent of $\xi$.
\end{lemma}
\begin{proof}
Two distinct heavy curves have at most $D^2$ common points by
B\'ezout's theorem. Indeed, a common geometric component together with
its conjugates would give a common factor over $K$. The union of
$\ceil{2n^\rho}$ heavy curves would contain at least
$2n-O_D(n^{2\rho})>n$ input points.

Partition the input arbitrarily into blocks of $\ceil{n^{2\rho}}$ points,
allowing the last block to be smaller. For $1\le l\le D$, put
$k=\binom{l+2}{2}$. For each choice of $k-1$ points in one block, form
the matrix of evaluations of the degree-$l$ homogeneous monomials on
their columns. If its rank is $k-1$, the signed maximal minors give a
kernel vector unique up to scale. Dehomogenize the resulting form and
retain the equation if it has degree exactly $l$ and is irreducible
over $K$. Divide by the leading coefficient in a fixed monomial order
for comparisons, retaining also the integral equation given by the
minors. Count each equation at most once per block.

All these minors have polynomially bounded conjugates, uniformly in
$\xi$, since $D$ depends only on $e,A$. To test irreducibility of a
bivariate polynomial of degree $l$, substitute $Y=X^{l+1}$ and factor
the resulting univariate polynomial over $K$~\cite{Lenstra}. Every
nonconstant factor maps to a nonconstant product of these factors up
to scale. There are a bounded number of products including multiplicities.
Recover the two exponents of each monomial by division with remainder
by $l+1$ and check divisibility in $K[X,Y]$ for every candidate of
degree strictly between $0$ and $l$. All these tests have polylogarithmic
bit cost.

If a block contains more than $D^2$ points of a heavy curve of degree
$l$, every degree-at-most-$l$ polynomial vanishing on those points
is a multiple of its defining polynomial by B\'ezout's theorem.
The evaluation matrix of those points has rank $k-1$, so the enumeration
recovers this curve. Blocks containing at most $D^2$ points of the
curve account for $O_D(n^{1-2\rho})$ points altogether. Thus every
heavy curve is recovered in at least $n^{1-3\rho}/4$ blocks.

The enumeration gives at most $n^{1+2\rho k_0+o(1)}$ candidates counted
with their block multiplicities. At most $n^{(2k_0+3)\rho+o(1)}$
distinct candidates meet the frequency threshold. Testing each of these
on the entire input gives the claimed bound.
\end{proof}

Let $h$ denote the number of heavy curves. We add to $\crosspairs$
all pairs incident to any point lying on two or more heavy curves
and remove these points. There are $O_D(nh^2)$ such pairs.
Write $P$ for the remaining set, $H_u$ for the subset of $P$ on the
$u$th heavy curve, and $S_0=P\setminus\bigcup_u H_u$. The sets $H_u$
and the singletons of $S_0$ partition $P$ into \emph{groups}. A pair
is \emph{eligible} if its endpoints belong to different groups. We
identify input indices with the corresponding points when specifying
subsets of $P$.

\subsection{A bound on zeros outside the heavy curves}

We use the determinant method of Heath-Brown~\cite{HB}. We first record
the height estimate we need. For a nonzero complex polynomial $G$ in a
fixed number of variables, let $\mathcal M(G)$ be its Mahler measure,
the exponential of the mean of $\log |G|$ on the unit torus. Then
\begin{equation}\label{eq:mahler}
  \|G\|_\infty\le 2^{\sum_i\deg_i G}\mathcal M(G),\qquad
  \mathcal M(GH)=\mathcal M(G)\mathcal M(H),\qquad
  \mathcal M(G)\le\|G\|_1 .
\end{equation}
Here the norms are the maximum and sum of absolute coefficients.
The first bound follows by applying the univariate coefficient bound
from Jensen's formula one variable at a time, integrating logarithms
in the other variables. The last two statements follow from the
definition.

\begin{lemma}[Nonconcentration over a number field]\label{lem:Kavoid}
In the specified real embedding, the zero set of any nonzero real
polynomial of degree $m\le n^\zeta$ contains at most
$n^{1-\rho+\zeta+o(1)}$ points of $S_0$.
\end{lemma}
\begin{proof}
We may assume $m\ge1$. Form the degree-$m$ evaluation matrix on the
points of $S_0$ where the polynomial vanishes, using their homogeneous
columns. Since matrix rank is invariant under extension of scalars, this
matrix has a nontrivial kernel over $K$. There are $O(m^2)$ columns, and
each entry has absolute value at most $n^{Am}$ at every embedding.
Using maximal minors, we obtain a nonzero integral kernel vector whose entries
have absolute value at most $\exp(O(m^3\log n))$ at every embedding.
For the counting argument, factor the resulting affine polynomial over
$K$. The algorithm does not compute this factorization.

We justify the height bound for an irreducible factor without assuming
unique factorization of elements. Normalize any nonzero coefficient of
the factor $G$ to one, and write the integral polynomial as $GH$.
At a finite prime the minimum coefficient valuation is additive under
multiplication. Indeed, after dividing out each minimum locally the
product of two nonzero residue polynomials is nonzero. Hence $H$ is integral
and $zG$ is integral for any nonzero coefficient $z$ of $H$. Applying the
bound~\eqref{eq:mahler} to both factors and
multiplying gives, at each embedding,
\[
 \|zG\|_\infty\le\|H\|_\infty\|G\|_\infty
          \le 2^{O(m)}\|GH\|_1 .
\]
Thus we can take each factor integral with the same logarithmic height bound.

Each factor of degree at most $D$ has fewer than $n^{1-\rho}$ zeros
in $S_0$. Fix an integral representative $G$ of a factor of degree
$l>D$. It has $O(l^2)$ singular points by B\'ezout's theorem applied
to $G$ and a nonzero partial derivative. For each nonsingular input
point on $G$ choose a prime
\[
                     p\in[n^{1/(8e)},2n^{1/(8e)}]
\]
dividing neither the norm of its coordinate $Z$ nor the norm of a
nonvanishing homogenized affine partial derivative at its column.
The two norms exclude $O_{e,A}(m^3\log n)$ primes. Such a prime exists
by the prime number theorem and $3\zeta<1/(8e)$. Assign the point to
any prime ideal $\frp$ above the chosen $p$.

Fix one such $\frp$ and an affine residue class of the points assigned
to it. The affine coordinates are integral at $\frp$. After interchanging
the coordinates if necessary, $G_Y$ is a unit throughout the class.
Fix $(x_0,y_0)$ in the class. Over the completed local ring the equation
$G(x_0+u,\phi(u))=0$ has a power series solution with $\phi(0)=y_0$.
Successively equating coefficients requires division only by
$G_Y(x_0,y_0)$. The series converges for $u\in\frp$ and Hensel's lemma
gives uniqueness of the solution congruent to $y_0$.

Take any $k_0$ points of the class and let $\Delta$ be the determinant
of the degree-$D$ homogeneous monomials evaluated on their columns.
Divide each row by its unit $Z^D$. The rows are now evaluations of one
vector-valued power series $\sum_{j\ge0}c_j u^j$ at increments in
$\frp$. In the multilinear expansion, any term choosing the same
exponent in two rows vanishes. Hence
$\Delta\in\frp^{0+1+\cdots+(k_0-1)}$. If $\Delta\ne0$ then
\[
 p^{\binom{k_0}{2}}\le |N_{K/\Q}(\Delta)|
                      \le (k_0!)^e n^{eADk_0},
\]
contrary to $(k_0-1)/(16e)>eAD$ for sufficiently large $n$.
The full evaluation matrix of the class therefore has rank less than
$k_0$, also when the class has fewer than $k_0$ points. A nonzero
polynomial of degree at most $D$ over $K$ vanishes on the class. It is
coprime to $G$, so the class contains at most $Dl$ points.

There are at most $e$ prime ideals above each $p$ and at most $p^{2e}$
affine residue classes for each ideal. Including singular points gives
$O_{e,D}(l n^{1/4+1/(8e)}+l^2)$ points per high-degree factor.
Summing over the factors gives
\[
 mn^{1-\rho}+O_{e,D}(mn^{1/4+1/(8e)}+m^2)
                           \le n^{1-\rho+\zeta+o(1)}.
\]
The same bound holds for a nonzero homogeneous form evaluated on the
columns, by setting $Z=1$.
\end{proof}

\section{Counting small congruence classes}\label{sec:count}

For a nonzero integral ideal $I$, let $[i]_I$ denote the class of $i$
modulo $I$ in $P$. We call a class \emph{large} if it contains at least
$n^{1-\mu}$ points and \emph{small} otherwise. The construction will
explicitly report eligible pairs in small classes for a selection of
moduli. We bound the total number of such pairs even if all moduli of
norm at most $n^B$ were used.

\begin{proposition}[Small classes]\label{prop:Ksmall}
For some constant $\delta_0>0$ depending only on the fixed parameters,
\begin{equation}\label{eq:Ksmall}
 \sum_{1\le\Nm(I)\le n^B}
 \#\big\{\{i,j\}\text{ eligible}: I\mid\gideal_{ij},\
                          |[i]_I|<n^{1-\mu}\big\}
 \le n^{2-\delta_0}.
\end{equation}
The sum is over nonzero integral ideals and counts repeated occurrences
of a pair for different moduli.
\end{proposition}

There are at most $e$ prime ideals above any rational prime. Thus
a nonzero integral ideal $J$ with $\Nm(J)\le n^B$ has at most
$\tau(\Nm(J))^e=n^{o(1)}$ ideal divisors, where $\tau$ is the integer
divisor function. Indeed for fixed $a>0$, the bound
$\tau(q)=O_a(q^a)$ follows from $v+1\le p^{av}$ for all sufficiently
large primes $p$, absorbing the finitely many exceptional primes into
the constant. Among the divisors of $J$ there are only $O(\log n)$
prime ideal powers, since the sum of their maximal exponents is at most
$\log_2\Nm(J)$.

\subsection{A weighted estimate for one refinement}

A small class modulo a product can be the intersection of large classes
for each of its prime ideal power factors. We first bound the effect of
one refinement on an arbitrary large subset of $S_0$. Put
\[
 Y=\sqrt{\log n},\qquad
 0<\alpha<\frac{\min(\zeta,\gamma)}{20B},\qquad
 \beta=\alpha/16,\qquad \theta=2\alpha\beta .
\]
Let $\mathcal C_{\mathfrak q}(S)$ consist of the congruence classes
of $S$ modulo $\mathfrak q$ of size at least two.

\begin{lemma}\label{lem:step}
Uniformly for $S\subseteq S_0$ of size $M\ge n^{1-\gamma}$,
\begin{equation}\label{eq:step}
 \sum_{\substack{\mathfrak q=\frp^a,\ a\ge1\\\Nm(\mathfrak q)\le n^B}}
 \Nm(\mathfrak q)^{-\theta}
 \sum_{U\in\mathcal C_{\mathfrak q}(S)} |U|^{2-\beta}
 \le L_n M^{2-\beta},\qquad
 L_n=O(Y+(\log n)Y^{-\alpha\beta})=o(\log n).
\end{equation}
\end{lemma}
\begin{proof}
There are at most $eY$ prime ideal powers of norm below $Y$. For each
integer norm, the rational prime is determined, and each prime ideal
above it gives at most one exponent. Each power contributes at most
$M^{2-\beta}$ since its classes are disjoint.

Fix a dyadic interval $[R,2R)$ with $R=2^jY$, $j\ge0$. Consider the
prime ideal powers in the sum whose norms are in this interval. There
are $O_e(R)$ of them, since the underlying rational prime is below
$2R$, and at most one power of each prime ideal occurs. In particular
the moduli are pairwise coprime. For each such modulus write $s=|U|$
for the size of a class in $\mathcal C_{\mathfrak q}(S)$. We call
the class light if $s\le M/R^\alpha$.

\paragraph{A determinant estimate for light classes.}
Set $d=\ceil{R^{\alpha/4}}$ and $k=\binom{d+2}{2}$. Choose a uniformly
random $k$-element subset of $S$. Let $\Delta$ be the determinant of the
$k\times k$ matrix whose rows evaluate the homogeneous monomials of
degree $d$ on the sampled columns.

Fix two points in a light class $U$ and condition on their inclusion
in the sample. The probability that the sample contains a third point
of $U$ is at most $(k-2)(s-2)/(M-2)=O(k/R^\alpha)=o(1)$.
The two prescribed rows are linearly independent since the corresponding
projective points are distinct and $d\ge1$. Expose the other rows one
at a time. If the rows exposed so far are independent and fewer than
$k$, some nonzero homogeneous form of degree $d$ vanishes at all their
points. For the next row to lie in their span the form must also vanish
at the next point. Lemma~\ref{lem:Kavoid} and a union bound give
\[
 \Pr[\Delta=0\mid\text{the two prescribed points are sampled}]
 \le \frac{k\,n^{1-\rho+\zeta+o(1)}}{M-k}=o(1).
\]
Here $d\le n^\zeta$, $k\le n^{\zeta+o(1)}$ and $2\zeta+\gamma<\rho$.
Consequently the conditional probability that $\Delta\ne0$ and the
sample meets $U$ in exactly the two prescribed points is at least $1/2$
for sufficiently large $n$, uniformly over the intervals.

Consider a class modulo $\mathfrak q=\frp^a$ sampled exactly twice.
Suppose the two coordinate contents have valuations $u\le v$ at $\frp$.
For a local uniformizer $\varpi$ their monomial rows have the form
$\varpi^{du}R_1,\varpi^{dv}R_2$ with
$R_2\equiv w R_1\bmod\frp^a$ for a unit $w$. Subtracting
$\varpi^{d(v-u)}w$ times the first row from the second gives a row
divisible by $\frp^a$. For a fixed modulus these operations use disjoint
pairs of rows. Thus each class sampled exactly twice contributes a
factor of $\mathfrak q$ to the principal ideal $(\Delta)$ when
$\Delta\ne0$. The contributions for different moduli in the interval
multiply by coprimality.

Put $X=\log|N_{K/\Q}(\Delta)|$ if $\Delta\ne0$, and $X=0$ otherwise.
At every embedding the determinant is bounded by $k!\,n^{Adk}$ in
absolute value. For a fixed light class the events that different pairs
are its only two sampled points are disjoint. Each pair is included
with probability $k(k-1)/(M(M-1))$. Linearity of expectation now gives
\[
 \frac{\log R}{2}\,\frac{k(k-1)}{M(M-1)}
        \sum_{\rm light}\binom{s}{2}\le \mathbb E X
            \le O_{e,A}(kd\log n).
\]
Since $\binom{s}{2}\ge s^2/4$ and $k=\Theta(d^2)$, we obtain
\[
               \sum_{\rm light}s^2=O_{e,A}(M^2 R^{-\alpha/4}\log n).
\]

\paragraph{Bounding the weighted sum.}
The sum of all class sizes over these moduli is $O_e(RM)$.

By H\"older's inequality,
\[
 \sum_{\rm light}s^{2-\beta}
 \le \Big(\sum_{\rm light}s^2\Big)^{1-\beta}
     \Big(\sum_{\rm light}s\Big)^\beta
 =O\big(M^{2-\beta}\log n\,R^{\beta-(1-\beta)\alpha/4}\big).
\]
For the other classes we use the fact that each pair is congruent modulo
only $O(\log n)$ prime ideal powers by~\eqref{eq:norm}.
Thus $\sum_{s\ge2}s^2=O(M^2\log n)$, and
\[
 \sum_{s>M/R^\alpha}s^{2-\beta}
 \le (R^\alpha/M)^\beta\sum_{s\ge2}s^2
 =O\big(M^{2-\beta}\log n\,R^{\alpha\beta}\big).
\]
We multiply both bounds by $R^{-\theta}$. Since
$\beta-(1-\beta)\alpha/4<0$ and $\theta=2\alpha\beta$, their sum is
$O(M^{2-\beta}\log n\,R^{-\alpha\beta})$. Summing over $R=2^jY$
proves~\eqref{eq:step}.
\end{proof}

\subsection{From prime ideal powers to arbitrary ideals}

\begin{proof}[Proof of Proposition~\ref{prop:Ksmall}]
We first count unordered pairs $\{i,j\}\subseteq S_0$ for which
\begin{equation}\label{eq:terminal}
                |S_0\cap[i]_{\gideal_{ij}}|<n^{1-\gamma}.
\end{equation}
Put $H=n^{1-\gamma}$. We count classes $U$ of $S_0$ modulo $I$
with $\Nm(I)\le n^B$ and $|U|\ge2$. Call $(I,U)$ admissible if, for
each maximal prime ideal power $\mathfrak q$ in the factorization of $I$,
the class modulo $I/\mathfrak q$ containing $U$ has size at least $H$
in $S_0$. This condition is vacuous for the unit ideal.

Let $W_j$ be the sum of $\Nm(I)^{-\theta}|U|^{2-\beta}$ over admissible
$(I,U)$ for which $I$ has $j$ distinct prime ideal divisors. We have
$W_0\le n^{2-\beta}$. Each admissible pair at level $j>0$ gives $j$
distinct parents by deleting one maximal prime ideal power. Each parent
$(J,V)$ is admissible since $|V|\ge H$ and further deletions only
enlarge the class. Conversely, for fixed $(J,V)$, putting back a power
$\mathfrak q$ coprime to $J$ partitions $V$ into its classes modulo
$\mathfrak q$. Applying Lemma~\ref{lem:step} to all parents of size at
least $H$ gives $jW_j\le L_n W_{j-1}$. Hence
\begin{equation}\label{eq:treeweight}
                    \sum_{j\ge0}W_j\le n^{2-\beta}\exp(L_n)
                                      =n^{2-\beta+o(1)} .
\end{equation}

For a pair satisfying~\eqref{eq:terminal}, take an inclusion-minimal
subset of the maximal prime ideal powers of $\gideal_{ij}$ whose product
$I$ gives a class $U=S_0\cap[i]_I$ of size below $H$. The subset may be
empty. Both points belong to $U$, and minimality makes $(I,U)$ admissible.
Each such class covers at most
\[
 \binom{|U|}{2}\le \tfrac12 H^\beta n^{B\theta}
                     \Nm(I)^{-\theta}|U|^{2-\beta}
\]
pairs. Summing by~\eqref{eq:treeweight}, we obtain at most
$n^{2-\gamma\beta+B\theta+o(1)}\le n^{2-\gamma\beta/2+o(1)}$ pairs,
since $B\theta=2B\alpha\beta<\gamma\beta/10$.

\paragraph{Counting all occurrences.}
For $I\mid\gideal_{ij}$, the class modulo $\gideal_{ij}$ is contained
in the class modulo $I$. Since $\gamma<\mu$, every pair in $S_0$
contributing to~\eqref{eq:Ksmall} satisfies~\eqref{eq:terminal}.
Accounting for all divisors of $\gideal_{ij}$ increases the bound by
a factor of at most $n^{o(1)}$.

For the remaining eligible pairs suppose $i\in H_u$ and $j\notin H_u$.
Let $F_u$ be the integral homogeneous equation of the $u$th heavy curve
from Lemma~\ref{lem:curves}. We have $F_u(v_j)\ne0$. If
$I\mid\gideal_{ij}$, then $I\mid(F_u(v_j))$. Indeed, at each prime
power dividing $I$, evaluate $F_u$ on locally primitive columns, use
projective congruence and homogeneity, and then multiply back by the
content of the outside column raised to $\deg F_u$.

For fixed $u,j$ the norm of $(F_u(v_j))$ is polynomially bounded,
so there are $n^{o(1)}$ choices of $I$. For each such modulus a small
class containing $j$ contributes at most $n^{1-\mu}$ choices of $i$.
Summing over $u,j$ gives $n^{2-\mu+\rho+o(1)}$ occurrences.
Combining the two estimates proves the proposition for every
$0<\delta_0<\min\{\gamma\beta/2,\mu-\rho\}$.
\end{proof}

\section{Block equations and prime divisors of their values}\label{sec:ideal}

We now give the algorithm of Theorem~\ref{th:ideallist}. Throughout
this section the constants in bit-length bounds may depend on
$e,A_0,A$. The exponent $a_{\rm blk}=100(e+1)$ bounding the work per
ordinary block, apart from scans of the input and a factor $1+h$,
is independent of $A_0$ and $A$.

Initialize $\cand=\{\mathcal O\}$. Whenever we process a modulus we
group the points by projective congruence. We add all eligible pairs
in small classes to $\crosspairs$ and insert the modulus into $\cand$
if we find a large class. Within each small class we sort by group
and enumerate pairs from distinct groups. After sorting, this costs
linear time in the class size plus the number of pairs reported.
Proposition~\ref{prop:Ksmall} bounds the total output.

We can afford full scans for ideals of small norm and for prime ideal
powers above a short list of exceptional rational primes. For the other
prime ideals we need to find the relevant residue classes without even
knowing the underlying rational primes.

\subsection{Small norms and exceptional characteristics}
We first enumerate the nonzero integral ideals of norm at most $T^{2e}$.
In an integral basis each such ideal is a sublattice of index at most
$T^{2e}$. We enumerate Hermite normal forms with entries bounded by
$T^{2e}$, check the index, and test closure under multiplication by
each element of the integral basis. For each surviving ideal we compute
its factorization and sort the points by the normalized keys of
Section~\ref{sec:local} for its prime power factors. Modular inversion
of a unit and reduction to canonical residues are lattice computations
in the integral basis. There are $O_e(T^{2e^3})$ candidates, so the
worst-case cost of these scans is $n^{1+2e^3\kappa+o(1)}$ before reporting
pairs. Here $2e^3\kappa<1/2$.

Write $\mathcal O$ in terms of the given integral primitive element
$\omega$ and let $f$ be its monic minimal polynomial. Let $D_0$ be the
absolute discriminant of $f$ times a common positive denominator for
the integral basis in power coordinates. It has $O(\log n)$ bits.
Factor $D_0$ by Corollary~\ref{cor:factor}. For every prime $p\mid D_0$,
use Lemma~\ref{lem:factorideal} to determine all prime ideals above $p$ and
process their powers of norm at most $n^B$ by full scans. There are
only polylogarithmically many such scans, and duplicates may be skipped.
For $p\le T$, large powers will be recovered as products of the
small moduli just scanned, as shown in Section~\ref{sec:listanalysis}.
It remains to find classes above primes $p>T$ not dividing $D_0$.
For these primes
\begin{equation}\label{eq:residue}
 \mathcal O/p\mathcal O\simeq\F_p[Z]/(f\bmod p),
 \qquad f\bmod p\ \text{squarefree}.
\end{equation}
Each root $z$ of $f$ in $\overline{\F}_p$ gives a homomorphism sending
$\omega$ to $z$. Its kernel on $\mathcal O$ is a prime ideal above $p$,
and every such ideal occurs. Conjugate roots defining the same kernel
give identical equality tests.

\subsection{Low-height equations for blocks of points}\label{sec:blocks}

Let $t=\ceil{n^\lambda}$, where $0<\lambda<\zeta$ will be fixed below.
Partition $S_0$ into blocks of $t$ points, allowing a shorter last
block. Each $H_u$ is a separate block with equation $F_u$. We now
construct an equation for each of the blocks of $S_0$.

\begin{lemma}[Block equations]\label{lem:block}
For each block $U$ of $S_0$, we can construct a nonzero homogeneous
polynomial $F_U\in\mathcal O[X,Y,Z]$ vanishing on $U$ and divisible by
no heavy curve equation over $K$, such that
\begin{equation}\label{eq:height}
 \deg F_U=O_e(\sqrt t),\qquad
 \max_{\sigma:K\hookrightarrow\C}
       \log(2+\|\sigma(F_U)\|_\infty)=O_{e,A_0,A}(t^{3/4}\log n).
\end{equation}
The time per block is $(1+h)\poly(t,\log n)$.
\end{lemma}
\begin{proof}
First seek an equation with coefficients in $\Z$. Put
$q=\ceil{t^{3/4}}$ and choose the least $l$ with
$\binom{l+2}{2}\ge et+q$. Thus $l=O_e(\sqrt t)$. Expanding the
evaluation of all homogeneous monomials of degree $l$ at one point
in the integral basis gives at most $e$ integer constraints.
The resulting matrix has rank $r\le et$. Its entries have
$O_{e,A_0,A}(\sqrt t\log n)$ bits. Indeed, the monomials have
absolute value at most $n^{Al}$ at every embedding, and conversion
to integral-basis coordinates uses an inverse embedding matrix whose
entries are $n^{O_{e,A_0}(1)}$ by Section~\ref{sec:arithmetic}.

Select $r$ independent columns, any $q$ other columns, and $r$ independent
rows of the resulting matrix. Denote this $r\times(r+q)$ integer matrix
by $M$. The lattice $\Lambda=\ker M\cap\Z^{r+q}$ has rank $q$ and
\[
 \det\Lambda\le\sqrt{\det(MM^{\mathsf T})}
          \le 2^{O(t^{3/2}\log n)} .
\]
Here $\det\Lambda$ is the covolume of $\Lambda$ in its span. To obtain
the first inequality, divide the exterior product of the rows of $M$ by
the gcd of its coordinates, the maximal minors of $M$. The resulting
primitive vector represents the saturated row lattice. Passing to the
orthogonal complement permutes these coordinates and changes some signs.
The bound now follows from Cauchy--Binet. For the second inequality, each
matrix entry has $O(\sqrt t\log n)$ bits, so the product of the $r$ row
norms is at most $2^{O(t^{3/2}\log n)}$.

We compute a basis of $\Lambda$ by integer normal forms or by the
augmented lattice construction in Section~\ref{sec:blockcost}. The LLL
algorithm~\cite{LLL} gives a nonzero $w\in\Lambda$ satisfying
\[
 \log_2\|w\|_2
 \le \frac{q-1}{4}+\frac{\log_2\det\Lambda}{q}
 =O\big(q+t^{3/2}(\log n)/q\big)=O(t^{3/4}\log n).
\]
Extending $w$ by zero on the omitted monomials gives a polynomial
vanishing at every point of $U$.

For each heavy curve, scale its equation over $K$ to have leading
coefficient one. Divide the block polynomial by this equation as many
times as possible. This preserves vanishing on $U$ because no point
of $S_0$ is on a heavy curve. The minimum coefficient valuation argument
in Lemma~\ref{lem:Kavoid} shows that every quotient is integral. At
each complex embedding, a removed factor has Mahler measure at least
$2^{-O_D(1)}$ by~\eqref{eq:mahler}, since one coefficient is one.
At most $O_e(\sqrt t)$ factors are removed, counting multiplicities.
Multiplicativity and~\eqref{eq:mahler} therefore give~\eqref{eq:height}
for the final quotient. The same bit bound holds for its integral-basis
coordinates. Each trial division can be implemented by a linear system
for the quotient coefficients over $K$, in $\poly(t,\log n)$ time.
\end{proof}

\subsection{Evaluating the block equations}

For each pair of distinct blocks $U,V$ we keep the value $F_V(v_i)$
for each $i\in U$ and $F_U(v_j)$ for each $j\in V$. We refer to one
such value together with its index as a \emph{record}. Each block
polynomial needs to be evaluated only once on the entire input.

For $U\subseteq S_0$ each integral-basis coordinate of an evaluation
has $O_{e,A_0,A}(t^{3/4}\log n)$ bits by~\eqref{eq:height}. Sieve small rational
primes whose product exceeds twice the bound on the absolute values
of these coordinates. By the prime number theorem a total of
$O_{e,A_0,A}(t^{3/4}\log n)$ bits of primes of size $\poly(t,\log n)$ suffices.
For each such $q$, tabulate the polynomial on all triples of
$\mathcal O/q\mathcal O$, a ring of cardinality $q^e$. We can look up
each evaluation at a reduced input column whether or not this ring is
a field. Fast product and remainder trees and Chinese
remaindering~\cite{CG} recover the signed integral-basis coordinates.
This costs $\tO(nt^{3/4})+\poly(t,\log n)$ bit operations per block.
We evaluate the $h$ heavy curve equations directly.

Since there are $O(n/t)$ blocks of $S_0$, the total record length and
the cost of scanning and reconstructing the values are bounded by
\begin{equation}\label{eq:budget}
                    \tO(n^2/t^{1/4}+n^{1+\rho}).
\end{equation}
The remaining overhead, including the kernel computations, division
and tabulation, is at most $O(n^{1+\rho}t^a(\log n)^a)$ for a fixed $a$.
The next subsection gives a value of $a$, after which we can fix
$\lambda$.

\subsection{Cost of computing and evaluating the block equations}\label{sec:blockcost}

We show that $a=a_{\rm blk}=100(e+1)$ suffices for the preceding
overhead bound. The dependence on $e$ will enter the choice of the
block size in Section~\ref{sec:listanalysis}.

\paragraph{Computing the short kernel vector.}
Use the full-rank matrix $M$ in Lemma~\ref{lem:block}, with
$m=r+q=O_e(t)$ columns. By choosing $r$ pivot columns, Cramer's rule
gives $q$ independent integer kernel vectors, each of length below
$2^J$ for an explicit $J=\tO(t^2)$. For instance take
$J=(m+2)\ceil{\log_2(2m(1+\max_{i,j}|M_{ij}|))}$ for $r>0$,
using the coordinate vectors directly if $r=0$. Apply LLL with Lov\'asz
parameter $3/4$ to the full-column-rank lattice with basis
\[
               \binom{I_m}{2^{J+m+1}M}.
\]
The first $q$ reduced vectors have lower block zero. Indeed, at the
first index $j$ where this fails, the Gram--Schmidt vector has length
at least $2^{J+m+1}$, since the preceding vectors have lower block
zero. Every later Gram--Schmidt length is at least $2^{-m/2}$ times
this one. If $j\le q$, one of the $q$ short kernel vectors would have
last nonzero basis coefficient at an index at least $j$, which is
impossible by orthogonal projection. The first $q$ vectors span the
kernel subspace and extend to a lattice basis. Their top blocks thus
form a reduced basis of the full integer kernel, with the same bound
on the first vector as in Lemma~\ref{lem:block}.

For clarity, a crude implementation already fits our budget. Let
$\mathcal D$ be the initial product of the squared prefix covolumes.
By Hadamard's inequality $\log_2\mathcal D=\tO(t^4)$. Each factor is
a positive integer. A full size reduction preserves the factors, and
each swap at a violated Lov\'asz condition decreases their product by
a factor at most $3/4$. Thus $\tO(t^4)$ passes suffice if we size-reduce
the entire basis and perform one such swap per pass until none is
needed. All Gram--Schmidt lengths lie between $\mathcal D^{-1/2}$ and
$\mathcal D^{1/2}$. A size-reduced vector has length at most
$\sqrt{m\mathcal D}$. In increasing basis order, reduce one vector
against earlier vectors in decreasing index order. Each of at most $m$
subtractions increases its length by a factor at most
$1+(1+\sqrt{\mathcal D})\sqrt{m\mathcal D}$, by rounding the
Gram--Schmidt coefficient and using integrality of the nonzero vector.
Consequently even intermediate entries have $\tO(t^5)$ bits.

Gram determinants and the minors for orthogonal projection have
$\tO(t^6)$ bits. Recomputing all $O(t^2)$ projection coefficients by
Cramer's rule after each of $O(t^2)$ reductions in a pass uses
$O(t^3)$ operations per determinant by fraction-free elimination.
With schoolbook integer operations the total cost is at most
$\tO(t^{4+2+2+3+12})=\tO(t^{23})$. Pivot selection and the trial
divisions of Section~\ref{sec:blocks} also fit within
$\tO((1+h)t^{30})$: after expansion in a fixed integral basis, each
system has $O_e(t)$ rows and columns with $\tO(t^2)$-bit entries
after clearing denominators. The number of trials is
$O_e(1+h+\sqrt t)$, including successful divisions.

\paragraph{Tabulation.}
By the prime number theorem the required primes can be taken below
$\tO(t)$ with $\tO(t)$ primes in all. Each table has at most
$\tO(t^{3e})$ entries. Direct evaluation of $O_e(t)$ monomials of
degree $O_e(\sqrt t)$ modulo a table prime takes $\tO(t^2)$ operations
per entry after reducing the coefficients once. These estimates,
together with~\eqref{eq:budget} and at most $n$ ordinary blocks, give
the claimed $a_{\rm blk}$ in the exponent of $t$, up to logarithmic
factors.
We require $0<\lambda<\zeta$ and $1+\rho+a\lambda<2$.

\subsection{Processing the evaluation records}
\paragraph{Zero values.}
Start a graph $\mathcal G$ on $P$. Add every pair within a block of
$S_0$ to both $\crosspairs$ and $\mathcal G$. For each $j\notin U$
with $F_U(v_j)=0$, add all eligible pairs $\{i,j\}$ with $i\in U$ to
both sets as well. Pairs within blocks contribute $O(nt)$ edges.
For each block of $S_0$, Lemma~\ref{lem:Kavoid} bounds the number of
zeros in $S_0$ by $n^{1-\rho+\zeta+o(1)}$. B\'ezout's theorem bounds
the number on each heavy curve by $O_{e,D}(\sqrt t)$, since we divided
out the defining equation of that curve. The equation of a heavy curve
has no zeros in $P$ outside its own block. Multiplying the bounds by
$|U|$ and summing gives at most
\[
             n^{2-\rho+\zeta+o(1)}+O_{e,D}(nh\sqrt t)
\]
additional pairs.

\paragraph{Nonzero values.}
Replace each nonzero value $w$ by $|N_{K/\Q}(w)|$. Computing the
determinant of a fixed-size multiplication matrix takes quasilinear
time in the bit length of the record and preserves~\eqref{eq:budget}.
Keep all nonzero records even for vertices of previously reported
pairs. Every eligible pair that is not already an edge has endpoints
$i\in U$, $j\in V$ in different blocks, with both records nonzero.
For any prime ideal
$\frp$ above $p$, local normalization and homogeneity give
\begin{equation}\label{eq:record}
 i\sim_{\frp}j\quad\Longrightarrow\quad
 p\mid N_{K/\Q}(F_V(v_i)),\qquad p\mid N_{K/\Q}(F_U(v_j)).
\end{equation}
These integers can have $\Theta(t^{3/4})$ bits or more. We do not
factor them. Instead we group their prime divisors by the records in
which they occur.

\subsection{Grouping the prime divisors of long records}\label{sec:graph}

On inputs of total bit length $L=n^{O(1)}$, we use \emph{essentially
linear} to mean $L\,n^{o(1)}$ bit operations. To remove all powers of
primes dividing $T!D_0$, form $W=T!D_0$ once by a product tree.
If there are no nonzero records, no additional vertex lists are
needed. Otherwise, for each positive norm record $w$, divide it by $\gcd(w,W^k)$, where
$k$ is the largest bit length of a record. This removes the
full power of every prime common to $w$ and $W$. A remainder tree
reduces $W$ modulo all records at once, and repeated squaring gives the
required modular powers. The cost is essentially linear in the record
lengths and the $O(T\log T+\log n)$ bits of $W$.

We only need to know which records share prime divisors. We give a
direct construction for this purpose. For the more general problem of
computing a coprime basis, see Bernstein~\cite{Bernstein}.

\paragraph{Splitting two lists.}
Given lists $(a_i)$ and $(b_j)$ of integers greater than one, each
internally pairwise coprime, split each $a_i$ into the part supported
outside the $b_j$ and the parts $a_{ij}$ supported on individual $b_j$.
Here a part includes the full powers in $a_i$ of the specified primes.
Omit unit parts throughout. If the total bit length is $L$, we can
split a number $x$ by the support of a product $Q$ by computing
$\gcd(x,Q^L)$ and the complementary quotient. First split by the
product of all $b_j$, then descend a balanced product tree on the $b_j$,
splitting at each node by the product of its left child. At each depth
the products and the incoming parts each have total length $O(L)$.
At each node, reduce the product modulo all incoming parts by a remainder
tree before modular powering. Thus the cost is $\tO(L)$ bit operations.

\paragraph{Grouping by support.}
Index all surviving records $w_r>1$ together. For a prime $p$ occurring
in these records put $D(p)=\{r:p\mid w_r\}$. For each distinct nonempty
support $D$ construct, without factoring,
\[
       M_D=\prod_{p:D(p)=D}p^{\min_{r\in D}v_p(w_r)} .
\]
Recurse on two halves of the records. A singleton returns its record
with its singleton support. At a merge apply the splitting procedure in
both directions to the two lists of moduli. Retain the outside parts
with their old supports. For each nonempty intersection of prime sets
indexed by $i,j$, take $\gcd(a_{ij},b_{ji})$ with the union of the two
supports. This gives the minimum valuation. Each global support determines
its restrictions to the two halves uniquely, so no two outputs have the
same support. The moduli are pairwise coprime and $M_D$ divides every
$w_r$ with $r\in D$. Thus, also at every recursive node,
\begin{equation}\label{eq:basis}
             \sum_D |D|\log(2M_D)\le 2\sum_r\log(2w_r).
\end{equation}
This bound pays for copying support lists, up to logarithmic factors.
Sorting the parts by $(i,j)$ and summing over the recursion gives
essentially linear time.

For $M=M_D$ let $V_M$ be the list of distinct vertex indices attached
to records in $D$. By~\eqref{eq:basis} the sum of $|V_M|\log(2M)$
is bounded by a constant times~\eqref{eq:budget}. For $p>T$ with
$p\nmid D_0$, every eligible pair congruent modulo a prime ideal above
$p$ is either already an edge or occurs together in $V_{M_{D(p)}}$
by~\eqref{eq:record}. It remains to test equality under the \emph{same}
homomorphism in~\eqref{eq:residue}.

\section{Recovering congruence classes and completing the list}\label{sec:rings}

We construct one graph on each vertex list $V_M$ that works
simultaneously for all prime ideals above the prime divisors of $M$.
The algorithm does not require the factorization of $M$.

\begin{lemma}[Connectivity modulo prime ideals]\label{lem:simult}
Let $M>1$ be coprime to $D_0$ and have bit length $n^{O(1)}$. Given a
list of $\ell$ input vertices, one can construct a graph on the list in
$\ell\log(2M)n^{o(1)}$ bit operations with the following property.
For every rational prime $p\mid M$ and every prime ideal $\frp$ above
$p$, each projective class modulo $\frp$ induces a connected subgraph.
\end{lemma}

\subsection{Partitions of primes and roots}\label{sec:rootgroup}
The objects being partitioned are the pairs $(p,z)$ with $p$ a prime
divisor of $M$ and $z$ a root of $f$ in $\overline{\F}_p$. We represent
a subset by a pair $(b,h)$ with $b\mid M$ and $h\in(\Z/b\Z)[Z]$ monic
of degree between one and $e$. We require $h\bmod p$ to divide $f\bmod p$
for every prime $p\mid b$. The pair represents all $(p,z)$ with $p\mid b$
and $h(z)=0$ in $\overline{\F}_p$.

Initially the partition consists of $(M,f)$. Throughout the construction
the distinct integer blocks $b$ are pairwise coprime and have product
$M$. Over each block at most $e$ monic polynomials partition the roots
of $f$ for every prime in the block. A refinement of $(b,h)$ must cover
exactly its represented pairs. Even when $p^2\mid b$, this invariant
concerns only reductions modulo $p$.

\paragraph{One zero test.}
Given a bounded-degree polynomial $G$, we refine $(b,h)$ according to
whether $G(z)=0$. We run the Euclidean algorithm on $h,G$.
To test a coefficient $a$ for zero, compute
\begin{equation}\label{eq:split}
 b_0=\gcd(b,a^k),\qquad b_1=b/b_0,\qquad k=\ceil{\log_2(2b)}.
\end{equation}
We compute $a^k$ modulo $b$. Since $k\ge v_p(b)$ for every $p\mid b$,
$b_0$ contains the full power of each prime common to $a$ and $b$.
Thus $\gcd(b_0,b_1)=1$. On the $b_0$ branch we set $a$ to zero. This
preserves its reduction at each represented prime. On the $b_1$ branch
$a$ is invertible. We discard blocks equal to one. Bounded degree gives
a constant bound on the number of branches.

On each branch we obtain a monic polynomial whose reductions are the
corresponding gcds over the residue fields. We divide $h$ by this monic
polynomial in the residue ring. The remainder vanishes modulo every
represented prime, so we may discard it. Squarefreeness ensures that
the gcd and the quotient separate the zero and nonzero roots. We omit
constant polynomials and transfer the other root groups of $b$ to the
refined integer blocks. A single test costs $\tO(\log(2b))$ bit operations.

\paragraph{Many tests.}
On a group $(b,h)$ put $L(b)=\ceil{\log_2(2b)}$. Two refinements
of the group can be merged as follows. Split one list of integer blocks
by the other as in Section~\ref{sec:graph}. Both lists have product $b$,
so each nonunit part is the gcd of its two parent blocks. On this part
intersect each left root group with each right root group by the preceding
gcd procedure. Whenever it splits the integer block, propagate the split
to all its root groups. On each initial part there are at most $e^2$ intersections to compute,
each of bounded degree. Over each resulting block the nonempty
intersections partition the roots, so at most $e$ survive.

For every resulting partition,
$\sum_{(b',h')} L(b')=O_e(L(b))$, even counting repeated integer blocks.
Indeed, the distinct blocks have product $b$ and each occurs at most $e$
times. Transfer each coefficient to all descendant blocks by a remainder
tree, then reduce by their monic polynomials. Thus merging two refinements
carrying strings of combined length $s$ per group costs $\tO((s+1)L(b))$
bit operations, including concatenation. The same bound holds for lists
of $s$ vertex labels of $O(\log n)$ bits, with logarithms absorbed in
$\tO$. To answer $s\ge1$ zero tests, solve the two halves independently
on the original group and merge. The test counts at each depth sum to
$s$, giving $\tO(sL(b))$ bit operations in all.
When several root groups over the same $b$ have been processed
independently, synchronize their integer partitions by at most $e-1$
such list splits and transfer their data in bulk. This preserves the
partition invariant at the same asymptotic cost.

\subsection{Equality classes over the residue fields}

\begin{proof}[Proof of Lemma~\ref{lem:simult}]
Use the $e$ integral representatives per vertex from
Section~\ref{sec:local}, expressed in power coordinates modulo $M$.
Their common denominator is invertible since it divides $D_0$. Test
all $3e$ coordinates per vertex simultaneously. In each resulting group
choose, for each vertex, the first coordinate position that is nonzero
in some representative, then the first such representative. This is
possible by local primitivity. The chosen coordinate is a unit in
$\mathcal A_{b,h}=(\Z/b\Z)[Z]/(h)$ since it is nonzero at every root
of the squarefree $h\bmod p$ for each $p\mid b$. Its multiplication
matrix has determinant coprime to $b$, so the adjugate gives its inverse.
Divide the entire triple by this coordinate. At each represented root
this gives the unique representative with first nonzero coordinate one.

For one normalized coordinate recursively split the vertex list into two
halves. Return a refinement in which the partition of vertices by equality
of this coordinate is the same at every root of each group. A singleton
has the trivial partition. At an internal node first merge the refinements
of the two children as in Section~\ref{sec:rootgroup}.

Within one group $(b,h)$, choose one representative of each class on
either side. The representatives on one side have distinct coordinate
values at every $(p,z)$ in the group. Write $z_i\in\mathcal A_{b,h}$
for the coordinate of a representative, $S$ for the set of left
representatives and $d_k(i)$ for bit $k$ of index $i$. Form
\begin{equation}\label{eq:bits}
 P(X)=\prod_{i\in S}(X-z_i),\qquad
 P_k(X)=\prod_{\substack{i\in S\\ d_k(i)=1}}(X-z_i).
\end{equation}
The empty product is one. Use product trees to form these polynomials
and remainder trees to evaluate them at all right representatives.
All divisors are monic, so zero divisors in $\mathcal A_{b,h}$ present
no difficulty. Apply the simultaneous zero tests to the results.

In each residue field, $P(z_j)=0$ exactly when the right representative
$j$ matches a left representative $i$. The match is unique, and
$P_k(z_j)=0$ exactly when $d_k(i)=1$. Thus $O(\log n)$ products recover
the matching index and tell us which classes to merge. All assertions
concern evaluations at the represented roots. When a group is refined,
reducing a stored representative by the new monic polynomial preserves
these evaluations, even if divisibility holds only modulo the primes.

At a node of $s$ vertices, multiplication of polynomials of degree
$O(s)$ in $X$ over $\mathcal A_{b,h}$ costs $\tO(sL(b))$ bit operations.
Use a bounded number of products modulo $b$ in the $Z$ coordinates,
packing $O(L(b)+\log(s+1))$ bits per coefficient to allow for carries,
then reduce modulo $h$~\cite{CG}. Monic division has the same bound.
The reversed divisor $Q$ has constant term one, and the iteration
$T\gets T(2-QT)$ doubles the precision of its inverse, over any
commutative ring. The product and remainder trees and the $O(s\log n)$
zero tests therefore cost $\tO(sL(b))$ for this group. Summing first
over groups, then over the disjoint vertex lists at one depth, gives
$\tO(\ell L(M))$. All recursion depths are logarithmic.

Run the three coordinate computations independently and merge their
refinements. Within each group sort by the three class labels and
connect each resulting class by a star. The same bit bound covers these
merges and the output. Each projective class at any represented root
is exactly one of the classes for which a star was drawn.
\end{proof}

\subsection{From the graph to the list of ideals}\label{sec:listanalysis}

\begin{proof}[Proof of Theorem~\ref{th:ideallist}]
We add the edges given by Lemma~\ref{lem:simult} on all vertex lists to
the initial graph. Fix a prime ideal $\frp$ over $p>T$ with $p\nmid D_0$.
By the coverage proved in Section~\ref{sec:graph} and Lemma~\ref{lem:simult},
every eligible pair congruent modulo $\frp$ is now joined by an edge or
by a path inside its class. The eligible
pairs in a class meeting two groups form a connected complete multipartite
graph. Hence each such class induces a connected subgraph.

For each edge $\{i,j\}$ we compute $\gideal_{ij}$ and factor this ideal
by Lemma~\ref{lem:factorideal}. Its norm has only $O(\log n)$ bits by~\eqref{eq:norm}.
Emit a record $(\frp,i,j)$ for each distinct such $\frp$ dividing
the edge label. Sort by $\frp$ and compute components on the incident
vertices only. No retained edge crosses classes modulo $\frp$.
Consequently each connected component meeting two groups is a full
class modulo $\frp$.

Sort within each retained component modulo successive powers $\frp^a$
up to norm $n^B$, starting at $a=1$. A finer class cannot leave its first
component. For powers already processed by a full scan we skip the
output step. For every other power we list the eligible pairs in small
classes and insert the power into $\cand$ if a large class occurs. Here we retain only $p>T$ with $p\nmid D_0$. Since
$\Nm(\frp)\ge p>n^\kappa$, both the number of powers per prime ideal
and the number of relevant prime ideals per edge are at most $K_0$.
Only vertices on edges need to be processed. Consequently the total
number of vertex occurrences before output is bounded by a constant
times the edge count. Proposition~\ref{prop:Ksmall} bounds all pair
outputs from small classes. Except for the unit ideal inserted at the
start, each modulus with a large class accounts for $\Omega(n^{2-2\mu})$
pairs including same-group pairs. Counting all ideal divisors over all
pairs gives $|\cand|\le 1+n^{2\mu+o(1)}=n^{2\mu+o(1)}$.

For a remaining eligible pair, partition the prime ideal factors of
$\gideal_{ij}$ over $p\le T$, with repetitions, by ending a segment when
its norm first exceeds $T^e$. Each such prime ideal has norm at most
$T^e$ and every segment has norm at most $T^{2e}$. Each completed segment has norm greater than $T^e\ge n^{e\kappa/2}$
for large $n$, so there are at most $2B/(e\kappa)$ completed
segments and at most one final unfinished segment, at most $K_0+1$
in all. Each remaining maximal prime power
above $p>T$ was examined either in a full scan for $p\mid D_0$ or in
the refinement of a component modulo its underlying prime ideal.
There are at most $K_0$ such powers. Since the
pair was never reported, each segment and each of these maximal prime
powers belongs to $\cand$. We form $\listL$ by enumerating all products
of at most $2K_0+1$ elements of $\cand$, allowing repetitions and retaining
only ideals of norm at most $n^B$. This includes every required ideal and
gives
\[
 |\listL|\le n^{2\mu(2K_0+1)+o(1)}\le n^\xi .
\]
Table~\ref{tab:cost} summarizes the costs. For the graph construction
we sum Lemma~\ref{lem:simult} over lists using~\eqref{eq:budget}.
The graph also contains the edges due to zero records, whose cost is
listed separately. Factoring each edge ideal takes $n^{o(1)}$ time
by Lemma~\ref{lem:factorideal}. All exponents in the table are
strictly below two by~\eqref{eq:pars} and the choice of $\lambda$.
Also $h=O(n^\rho)\le n^\xi$. It remains to specify a common saving
for the worst-case time and the number of reported pairs.
\begin{table}[htbp]
\centering
\small
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}ll@{}}
\toprule
Operation & Exponent of $n$, up to $o(1)$\\
\midrule
Heavy curves and intersections & $1+(2k_0+3)\rho$\\
Eligible pairs in small classes & $2-\min\{\gamma\beta/2,\mu-\rho\}$\\
Full scans for small ideals & $1+2e^3\kappa$\\
Full scans above primes dividing $D_0$ & $1$\\
Block equations and tabulation & $1+\rho+a\lambda$\\
Pairs within blocks and zero records &
$\max\{1+\lambda,\,2-\rho+\zeta,\,1+\rho+\lambda/2\}$\\
Nonzero records and their graphs &
$\max\{2-\lambda/4,\,1+\rho\}$\\
Products of recorded ideals & $2\mu(2K_0+1)$\\
\bottomrule
\end{tabular}
\caption{Worst-case costs for the ideal list in Theorem~\ref{th:ideallist}.
Here $a=100(e+1)$ by Section~\ref{sec:blockcost}.}
\label{tab:cost}
\end{table}

\emph{Choice of parameters.}
Fix a positive integer $E\ge e$, take $A$ integral, and assume
$0<\xi\le1/8$ is rational. In~\eqref{eq:pars} and
Lemma~\ref{lem:step} take
\[
 \begin{aligned}
 \kappa&=\frac1{8E^3},&
 \mu&=\frac{\xi}{2^{12}E^4 A},&
 \rho&=\frac{\xi}{2^{20}E^4 A^2},&
 \lambda&=\frac{\rho}{16},\\
 \gamma&=\frac{\rho}{4},&
 \zeta&=\frac{\rho}{10},&
 \alpha&=\frac{\rho}{2^{10}EA},&
 \beta&=\frac{\alpha}{16}.
 \end{aligned}
\]
Keep $\theta=2\alpha\beta$. We have $B\le4EA$, $D\le128 E^2 A$,
$k_0\le2^{15} E^4 A^2$ and $K_0+1\le2^7 E^4 A$. In particular,
$20(K_0+1)\mu<\xi$, $100k_0\rho\le 100\xi/32<1$ and
$20B\alpha<\zeta$. The remaining strict inequalities follow from
$\rho/\mu=1/(256A)$, $\lambda=\rho/16$ and $\gamma>\zeta$. Put
\[
        u_*=\frac{\gamma\beta}{2}
          =\frac{\rho^2}{2^{17}EA}.
\]
In Table~\ref{tab:cost} the small-class saving is $u_*<\mu-\rho$.
The other terms near two save at least
$\min\{\rho-\zeta,\lambda/4\}=\rho/64>u_*$.
All remaining exponents are at most $3/2$, using
$1+\rho+100(e+1)\lambda<3/2$ for tabulation. In particular we can use $\delta_0=3u_*/4$ in
Proposition~\ref{prop:Ksmall}. Since
$u_*=\xi^2/(2^{57}E^9A^5)$, taking
$\delta=u_*/2=\xi^2/(2^{58}E^9 A^5)$ absorbs every $n^{o(1)}$
factor in both the work and the number of reported pairs. This proves~\eqref{eq:listcost} and completes the proof of
Theorem~\ref{th:ideallist}.
\end{proof}

\subsection{Specialization to integer and rational inputs}\label{sec:listcost}

\begin{proof}[Proof of Proposition~\ref{prop:gcd}]
Take $K=\Q$, with primitive element $0$, and $e=E=1$.
Equip the points with any coloring if none is specified.
For primitive columns the two content ideals in~\eqref{eq:ideals}
are both $\Z$, so $\gideal_{ij}=g_{ij}\Z$. Every nonzero integral
ideal has a unique positive generator equal to its norm. Replace
each ideal in $\listL$ by that generator. By~\eqref{eq:norm} the
generators are at most $n^{2A+2}$. The exceptional pairs and curve
groups are unchanged. In particular this construction makes no
reference to a collinearity algorithm over $\Q$. By~\eqref{eq:listcost} the saving is exactly
the value in~\eqref{eq:gcdcost}. The list construction depends only on the arithmetic
algorithms and the estimates in Sections~\ref{sec:heavy}--\ref{sec:rings}.
\end{proof}

With Proposition~\ref{prop:gcd} proved, the savings in
\eqref{eq:int-exp}, \eqref{eq:rat-exp} and~\eqref{eq:singlecost} follow
unconditionally from the subroutines above. We now
allow the field generated by the coordinates of all points to have
unbounded degree.

\section{Algebraic coordinates in several number fields}\label{sec:many}

Theorem~\ref{th:field} requires a single field of bounded degree.
The input of Theorem~\ref{th:alg} only bounds the degree of each
coordinate separately. Our reduction constructs several instances
of Theorem~\ref{th:field}, potentially over different fields.
A field containing two points of a witness can have a subfield missing
from the field of the third. We use a recursion to account for the possible
intersections without examining all pairs of input points.

\subsection{Lines through conjugate points}

Write $P_i=(x_i,y_i)$, and let $K_i$ be the normal closure of
$\Q(x_i,y_i)$ over $\Q$. The compositum of the splitting fields of the
two defining polynomials has degree at most $L=(d!)^2$, so
$[K_i:\Q]\le L$. Our goal is to find a Galois extension $F/\Q$ of
bounded degree for which the three fields $FK_i$ of a witness have
pairwise intersection $F$. Since the witness is unknown, we construct a
family of candidate fields. We first test a set of lines on which the
argument by conjugation need not apply.

For each $P_i$ list every line joining it to a different conjugate.
Normalize the coefficients by the first nonzero coefficient and retain
only lines with real normalized coefficients. There are $O_d(n)$ lines.
Use Lemma~\ref{lem:pairs} and the color family
to test for three original points on any such line in $n^{3/2+o(1)}$
time. Here a conjugate of $P_i$ means the image of both coordinates
under the same embedding. A line supporting a real witness is real, so after a negative test
a witness line contains no other conjugate of any of its three points.
This property is preserved under simultaneous application of a field
automorphism to the configuration, even if the image line is complex.

\subsection{A recursion on normal subfields}
The root has base field $F=\Q$. A node at depth $j$ has a Galois base
field $F/\Q$ with $[F:\Q]\le L^3$. At this node we set $E_i=FK_i$ for
every input index $i$. Each node retains the entire input. Let
$s_0=\ceil{\log_2(L^3)}+1$, and let $0<\nu_0<\cdots<\nu_{s_0}<1$ be
constants to be fixed in the running time analysis. For each $i$ we
enumerate all fields $G$ satisfying
\[
 F\subsetneq G\subseteq E_i,\qquad G/\Q\ \text{Galois},\qquad
 [G:\Q]\le L^3 .
\]
Each $E_i$ is normal over $\Q$ and has bounded degree, so there are at
most $O_d(1)$ such fields per index. We group equal embedded fields by
Lemma~\ref{lem:key}. Write $S_G$ for the set of indices listing $G$.
We perform the following three steps.
\begin{enumerate}
\item If $|S_G|<n^{1-\nu_j}$, add all pairs in $S_G$ to one list
shared by all such fields at this node. Since $\sum_G|S_G|=O_d(n)$, the
list has size $O_d(n^{2-\nu_j})$. Test it once by Lemma~\ref{lem:pairs}.
\item If $|S_G|\ge n^{1-\nu_j}$, create a child with base field $G$.
There are $O_d(n^{\nu_j})$ children. A witness with two indices in $S_G$
may have its third index outside $S_G$, which explains why the child
must retain all points.
\item Run the algorithm of Section~\ref{sec:pencil} at the current node.
It detects witnesses for which all three pairwise intersections equal
$F$ without computing the intersections for all pairs.
\end{enumerate}

\begin{lemma}[Coverage of the recursion]\label{lem:rec}
Every witness remaining after the line test contains a pair tested in
step~1 or reaches a node at which the three pairwise intersections equal
the base field. The recursion has depth at most $s_0$.
\end{lemma}
\begin{proof}
Fix a witness with normal closures $K_1,K_2,K_3$ and put $M=K_1K_2K_3$.
We follow a path on which $F\subseteq M$. This holds at the root.
If $G=E_i\cap E_j$ strictly contains $F$ for two indices of the witness,
then $G$ is Galois over $\Q$ and $G\subseteq M$. In particular
$[G:\Q]\le[M:\Q]\le L^3$. Both indices therefore belong to $S_G$.
Either step~1 tests their pair or step~2 creates a child with base
field $G\subseteq M$. Every edge of the recursion tree at least doubles
the degree of the base field. The degree bound $L^3$ proves termination
and gives the asserted depth bound.
\end{proof}

\section{Conjugate configurations and pencils of curves}\label{sec:pencil}

Fix a node with base field $F$, and write $F_0=F\cap\R$ in the given
embedding. We will associate a point over $F_0$ with each $P_i$ and
relate collinearity of the new points to collinearity of the specified
input points. Set $r_i=[F(P_i):F]$ and define the homogeneous form
\begin{equation}\label{eq:Q}
 Q_i(U,V,W)=\prod_{\substack{\sigma:F(P_i)\hookrightarrow\C\\
                              \sigma|_F=\mathrm{id}}}
              \big(\sigma(x_i)U+\sigma(y_i)V+W\big).
\end{equation}
The factors are distinct, and the coefficient of $W^{r_i}$ is one.
The product is invariant over $F$. Complex conjugation preserves $F$
as a set and fixes $P_i$, so it permutes the factors and the coefficients
belong to $F_0$. In the dual plane a point $[U:V:W]$ represents a line
of the original plane. Membership in $Q_i=0$ means that this line contains
some conjugate of $P_i$ over $F$.

\begin{lemma}[Pencil relation]\label{lem:pencil}
Let $P_1,P_2,P_3$ be a witness left after the conjugate-line test, with
$E_i\cap E_j=F$ for each pair. Then $r_1=r_2=r_3=r$. The three normalized
forms are distinct. For $r\ge2$, each two sets of dual lines intersect
in $r^2$ distinct transverse points, and
\begin{equation}\label{eq:pencil}
 Q_3=\lambda Q_2+\mu Q_1,\qquad \lambda+\mu=1,\qquad
 \lambda,\mu\in F_0.
\end{equation}
\end{lemma}
\begin{proof}
The extensions $E_i/F$ are Galois. Since $E_i\cap E_j=F$ for $i\ne j$,
they are pairwise linearly disjoint over $F$. Consequently, for any
two indices $i,j$, every choice of an $F$-conjugate of $P_i$ and an
$F$-conjugate of $P_j$ is realized by a single automorphism of
$E_1E_2E_3$ fixing $F$. Indeed, the prescribed images extend to
automorphisms of $E_i$ and $E_j$ over $F$. Linear disjointness combines
these on $E_iE_j$, and normality extends the result to the compositum
of all three fields. We never prescribe the third image independently.

An automorphism fixing $F,P_1,P_2$ fixes their line. If it moves $P_3$,
that line contains another conjugate, a case already tested. By the fixed
field correspondence in a common normal extension,
$P_3\in F(P_1,P_2)$. Cycling the roles gives
\[
 F(P_1,P_2)=F(P_1,P_3)=F(P_2,P_3).
\]
By pairwise linear disjointness their degrees over $F$ are
$r_1r_2,r_1r_3,r_2r_3$, respectively. Thus $r_1=r_2=r_3$. If two conjugate
orbits intersected, they would be equal. The witness line would then
contain two distinct conjugates of the same point, contrary to the line
test. Thus the three forms have pairwise disjoint sets of linear factors.

Choose any factor line from $Q_1$ and one from $Q_2$. Their intersection
is the image of the dual point of the witness line under simultaneous
conjugation. It belongs to $Q_3=0$ and to no other factor of $Q_1$ or
$Q_2$, since applying the inverse automorphism would contradict the
conjugate-line test. This gives the $r^2$ transverse intersections.
On each component line $\ell$ of $Q_1$, the two restrictions $Q_2|_\ell$
and $Q_3|_\ell$ are binary forms of degree $r$ sharing $r$ distinct zeros.
The latter is a scalar multiple of the former. At the intersection of
two lines of $Q_1$, $Q_2$ is nonzero, so the scalar is independent of
$\ell$. Thus $Q_3-\lambda Q_2$ is divisible by all distinct factors of
$Q_1$. The degrees agree, and comparing the $W^r$ coefficient proves
\eqref{eq:pencil}. Solving the independent two-column system over $F_0$
gives the asserted coefficient field.
\end{proof}

Partition the points by $r_i$. Lemma~\ref{lem:pencil} shows that we
need only search within one part at a time. For $r_i=1$ both coordinates
of $P_i$ lie in $F_0$, so we can invoke Theorem~\ref{th:field} directly.
Fix $r\ge2$. Delete the common coefficient of $W^r$ and write $q_i$ for
the vector of the remaining coefficients of $Q_i$. Equation~\eqref{eq:pencil}
implies that $q_1,q_2,q_3$ are collinear in an affine space of bounded
dimension over $F_0$. The converse can fail even for $r=2$.

\begin{example}[Dependence on the specified root]\label{ex:roots}
Over $F=\Q$ let
\[
 a=(1-\sqrt2,0),\qquad b=(0,-\sqrt3/3),\qquad c=(-1,\sqrt6/3).
\]
All three lie on $(1+\sqrt2)x+\sqrt3\,y+1=0$, and
\[
 \begin{aligned}
 Q_a&=(W+U)^2-2U^2,\qquad Q_b=W^2-V^2/3,\\
 Q_c&=(W-U)^2-2V^2/3=2Q_b-Q_a .
 \end{aligned}
\]
Replacing $c$ by $c'=(-1,-\sqrt6/3)$ leaves the three forms unchanged.
The line through $a,b$ evaluates to $-2\sqrt2$ at $c'$. Thus a test
of the coefficient relation alone would accept a false witness.
\end{example}

\subsection{A rank test for the specified roots}\label{sec:root-tests}

Fix an input point $a$. Restrict a form $Q_b$ of the same degree to
the dual line of $a$ by putting
\begin{equation}\label{eq:restrict}
 R_{a,b}(S,T)=Q_b(S,T,-x_a S-y_a T)
  =\prod_{b'}\big((x_{b'}-x_a)S+(y_{b'}-y_a)T\big),
\end{equation}
where $b'$ ranges over the conjugates of $b$ over $F$. Each real
projective root $[S:T]$ represents the line through $a$ with normal
$(S,T)$. Order these roots by increasing slope $-S/T$, placing the
vertical direction $[1:0]$ last. The line through $a,b$ gives the root
$d(a,b)=[y_a-y_b:x_b-x_a]$.

Define $\operatorname{rk}(a,b)$ to be the rank of $d(a,b)$ among the distinct real
projective roots of $R_{a,b}$. Set $\operatorname{rk}(a,b)=\bot$ if $R_{a,b}$ is
identically zero or if $d(a,b)$ is a multiple root. The range is
$[r]\cup\{\bot\}$. This is a fixed-complexity semialgebraic predicate.
Section~\ref{sec:project} gives explicit affine sign tests for this predicate.

\begin{lemma}[Direction ranks]\label{lem:roots}
Suppose $a,b,c$ are distinct points of the same degree $r\ge2$ and
\begin{equation}\label{eq:tests}
                 \operatorname{rk}(a,b)=\operatorname{rk}(a,c)\ne\bot .
\end{equation}
Then $q_a,q_b,q_c$ are pairwise distinct. If these vectors are
collinear, so are $a,b,c$. Conversely, every witness satisfying the
hypotheses of Lemma~\ref{lem:pencil} with $r\ge2$ satisfies~\eqref{eq:tests}.
\end{lemma}
\begin{proof}
Equality of $q_a$ with either other vector would give a zero restriction.
If $q_b=q_c$, the two restrictions would be identical. Equal ranks
would then give the same root for $b$ and $c$. Since $b,c$ are distinct
factors of the same form, that root would have multiplicity at least
two, contrary to the definition of the rank.

For distinct collinear vectors, normalization gives
$Q_c=\lambda Q_b+(1-\lambda)Q_a$ with $\lambda\ne0$.
Restriction to the dual line of $a$ kills $Q_a$, whence
\[
                         R_{a,c}=\lambda R_{a,b}.
\]
The two ordered root sets coincide. Thus equal ranks select the same
line through $a$, proving collinearity. For a witness as in
Lemma~\ref{lem:pencil}, transversality gives simple roots, the two
restrictions are proportional, and both specified roots represent
the witness line. Their ranks agree.
\end{proof}

\subsection{Batching the rank tests}\label{sec:project}

Put $a$ on the column side of Corollary~\ref{cor:pair}. Store the
conjugates $b'$ of $b$ over $F$ in the row, marking $b$ itself. Each
factor in~\eqref{eq:restrict} has real and imaginary coefficient vectors
$\Re(b')-a$ and $\Im(b')$. Two zero vectors give the zero restriction.
Otherwise the factor has a real projective root precisely when the
two vectors are dependent. Take either nonzero vector for its direction.
Coordinate signs and pairwise determinants suffice to order the
directions, including the vertical one, and to detect repeated roots.
Each determinant is affine in $a$, since any two nonconstant vectors
have the same linear part $-a$. This computes the rank with $D=2$
and $p(2)=532$, independently of the number of conjugates.

Fix the colors of $a,b,c$. Apply Corollary~\ref{cor:pair} to
$\operatorname{rk}(a,b)$ and $\operatorname{rk}(a,c)$ with $R_0=\ceil{n^\chi}$ for a small
constant $\chi>0$. Test all exceptional pairs in the original plane
by Lemma~\ref{lem:pairs}. For rectangles $A\times B$ and $A'\times C$
with the same rank in $[r]$, retain
\[
                      (A\cap A')\times B\times C.
\]
Every remaining witness of Lemma~\ref{lem:pencil} occurs in a retained
product. Discard empty products. In a nonempty product any two points of
different colors extend to a triple in that product. By
Lemma~\ref{lem:roots} their coefficient vectors are distinct. We may merge equal vectors
within a color and keep any one of their original indices. Every choice
of representatives still satisfies~\eqref{eq:tests}.

\subsection{A single projection for all triples}\label{sec:projection}

The vectors $q_i$ may have more than two coordinates. We encode such a
vector by a polynomial and evaluate it at two powers of the same integer.
The next lemma controls the height of the image directly from the
homogeneous coordinates. In particular, no bound on the height of a
primitive element enters the projection.

\begin{lemma}[Projection by two evaluations]\label{lem:project}
Let $K\subseteq\R$ have degree $e\le E$, and let $m,E,H$ be fixed
positive integers. Suppose that each point $z\in K^m$ in a finite set
is given by a column
\[
 (a_{z,0},\ldots,a_{z,m-1},b_z)^{\mathsf T}\in\OK^{m+1},
 \qquad b_z>0,\qquad z_j=a_{z,j}/b_z,
\]
with all conjugates of the entries bounded in absolute value by $n^H$.
Put
\[
 P_z(T)=\sum_{j=0}^{m-1}z_j T^j,\qquad
 B=n^{(3H+4)E},\qquad \pi(z)=\big(P_z(B),P_z(B^2)\big).
\]
For sufficiently large $n$, $\pi$ is injective on the set and preserves
collinearity in both directions for all triples. Its images have integral
homogeneous columns with last entry $b_z$ and all conjugates bounded by
\begin{equation}\label{eq:projectionheight}
                    n^{H+1+2(m-1)(3H+4)E}.
\end{equation}
\end{lemma}
\begin{proof}
For distinct points $x,y$ the polynomial $P_y-P_x$ is nonzero. For a
triple $x,y,z$ put $f=P_y-P_x$ and $g=P_z-P_x$. The determinant of
the two projected differences is $D(B)$, where
\begin{equation}\label{eq:detproject}
              D(T)=f(T)g(T^2)-f(T^2)g(T).
\end{equation}
We claim that $D$ vanishes identically exactly when $f,g$ are linearly
dependent. One direction is immediate. If they are independent and have
equal degree, subtract a multiple of $f$ from $g$ to cancel its leading
term. This leaves $D$ unchanged and $g$ nonzero. For distinct degrees
$i,j$ the two products have degrees $i+2j$ and $2i+j$, which differ.
This proves the claim. Linear dependence here is equivalent to
collinearity of $x,y,z$, by comparing coefficients.

It remains to rule out cancellation at the chosen integer $B$.
Use the original polynomials, before the degree reduction. Write
$A_x=b_xP_x$, and similarly for $y,z$. For pairs use
$b_xb_y(P_y-P_x)$, and for triples use
\[
 b_xb_yb_zD(T)=
 \det\begin{pmatrix}
 A_x(T)&A_x(T^2)&b_x\\
 A_y(T)&A_y(T^2)&b_y\\
 A_z(T)&A_z(T^2)&b_z
 \end{pmatrix}.
\]
Both polynomials have coefficients in $\OK$. Under every embedding a
coefficient has absolute value at most $6m n^{3H}\le M=n^{3H+3}$
for large $n$. Indeed, in each of the six products at most $m$ pairs of
indices contribute to a given power. The field norm of any nonzero
coefficient has absolute value at least one, so the coefficient has
absolute value at least $M^{-(e-1)}$ in the given embedding.

If either polynomial is nonzero of degree $k$, its leading term at $B$
has absolute value at least $B^k M^{-(e-1)}$. All lower terms together
have absolute value at most $MB^k/(B-1)$, which is strictly smaller
since $B-1>M^e$. The same $B$ therefore works for all pairs and triples.
Finally, the column $(A_z(B),A_z(B^2),b_z)^{\mathsf T}$ has conjugates
bounded by $m n^H B^{2(m-1)}$, giving~\eqref{eq:projectionheight}.
\end{proof}

\subsection{Uniform bounds on the projected instances}\label{sec:heights}

Set
\begin{equation}\label{eq:heightparams}
 E=(d!)^6,\qquad U=d^2,\qquad H=8CU,\qquad A=2^7 C E d^6.
\end{equation}
At every node $[F_0:\Q]\le [F:\Q]\le E$. The degree
$r_i=[F(P_i):F]$ is at most $U$. Let $l_i$ be the product of the
absolute leading coefficients of the two input polynomials for $P_i$.
Then $1\le l_i\le n^{2C}$, and $l_i x_i,l_i y_i$ are algebraic integers
with conjugates bounded by $n^{3C+1}$ by the root bound.
Consequently $b_i=l_i^{r_i}$ clears all coefficients of $Q_i$ at once.
Indeed, $b_i Q_i$ is a product of $r_i$ linear forms with integral
coefficients, and all coefficients of the product belong to $F_0$.
Their conjugates have absolute value at most
$3^{r_i} n^{(3C+1)r_i}\le n^H$. This also bounds $b_i$.

For each degree $r\ge2$ the vectors $q_i$ have
$m=\binom{r+2}{2}-1=r(r+3)/2\le 2U^2$ coordinates.
Apply Lemma~\ref{lem:project} with columns $(b_iq_i,b_i)^{\mathsf T}$
over $F_0$. We can compute the images once for the entire degree class and
use the original coordinates for the rank tests. The exponent in~\eqref{eq:projectionheight}
is at most
\[
 H+1+2(m-1)(3H+4)E
   \le 9CU+4U^2\cdot 28CU E
   \le 121 CE U^3 < A .
\]
For $r=1$ use the original plane points with last coordinate $l_i$.
Apply Theorem~\ref{th:field} once for the degree-one class and once
for each nonempty retained product of higher degree, keeping the
original index of every representative. In the degree-one case the original points are distinct. In each
higher-degree product, Lemmas~\ref{lem:roots} and~\ref{lem:project}
guarantee disjoint color classes after projection.
The field $F_0$ is the fixed field of complex conjugation on $F$.
Section~\ref{sec:arithmetic} gives a short description and the reduced
power coordinates of the entries. The depth bound in
Lemma~\ref{lem:rec} makes the field-description exponent $A_0$ uniform
over the recursion. The choice of $A$ is independent of $A_0$ and of
the rectangle parameter $\chi$.

\section{Proof of the main theorem}\label{sec:finalcost}
\subsection{Correctness and running time on the word RAM}

\begin{proof}[Proof of Theorem~\ref{th:alg}]
Fix one of the colorings from Section~\ref{sec:prelim}. At a
node, use the subfield recursion of Section~\ref{sec:many} and test
the degree classes over $F_0$ as in Section~\ref{sec:heights}. We
keep all original indices, including when a point is tested at more
than one node.

\emph{Correctness.}
The initial line test and Lemma~\ref{lem:rec} cover every witness by
a line, a listed pair, or a node at which all three pairwise intersections
equal the base field. At such a node Lemma~\ref{lem:pencil} places all
three points in the same degree class. For $r=1$ we test the original
points over $F_0$. For $r\ge2$ their coefficient vectors are distinct
and collinear. Lemma~\ref{lem:roots} ensures that the witness is found
by an exceptional pair test or survives in a retained product.
Lemma~\ref{lem:project} preserves its collinearity. Conversely, every
collinear triple reported in a projected instance gives a collinear
triple of coefficient vectors, and the direction ranks show that
the retained original indices give a witness. We can check every
reported triple by evaluating the original determinant.

\emph{Running time.}
Use the bounds $E,A$ just obtained and put
\[
 \sigma=\frac{\xi^2}{2^{60}E^9A^5},\qquad
 \chi=\frac{\sigma}{2^{12}},\qquad s=\frac{\chi}{4}.
\]
The first choice is valid in every call to Theorem~\ref{th:field}
by~\eqref{eq:singlecost}. The short field descriptions have a
uniform height bound because the depth is bounded in terms of $d$.

There are at most $U$ degree classes at a node. Computing all the
forms and projecting their coefficient vectors takes $\tO(n)$ time
because the degree and the number of conjugates per point are bounded.
At each node the subfield keys take $n^{1+o(1)}$ time by
Lemma~\ref{lem:key}. For the two rank tests, take $R_0=\ceil{n^\chi}$.
Each uses column dimension two by Section~\ref{sec:project}.
The bound in Section~\ref{sec:rectcost} gives at most
$\tO(n^{2p(2)\chi})=\tO(n^{1064\chi})$ rectangle pairs.
Since $1064\chi<\sigma/3$, there are at most $n^{\sigma/3}$
pairs for large $n$. Constructing and intersecting the rectangles
and projecting their points takes $\tO(n^{1+1064\chi})$ time in
addition to the cost of listing the exceptional pairs. The projected
instances take $O(n^{2-2\sigma/3})$ time in total.
Listing the $O(n^2/R_0)$ exceptional pairs and testing them by
Lemma~\ref{lem:pairs} takes $n^{2-\chi/2+o(1)}$ time. Thus the
work per node, excluding step~1 and the recursive calls, is
$O(n^{2-s})$. Table~\ref{tab:node} separates these costs from the
work that depends on the depth.

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.17}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llr@{}}
\toprule
Operation & Quantity bounded & Time at one node\\
\midrule
Field keys and coefficient vectors & $O_d(n)$ records & $n^{1+o(1)}$\\
Forming the retained products & $\tO(n^{1064\chi})$ products & $\tO(n^{1+1064\chi})$\\
Exceptional rank tests & $O_d(n^{2-\chi})$ pairs & $n^{2-\chi/2+o(1)}$\\
Single-field searches & $O_d(n^{\sigma/3})$ calls & $O(n^{2-2\sigma/3})$\\
Step 1 of the recursion & $O_d(n^{2-\nu_j})$ pairs & $n^{2-\nu_j/2+o(1)}$\\
\bottomrule
\end{tabular*}
\caption{Work at a node of depth $j$, excluding its children. The cost
of listing exceptional pairs is included in the corresponding tests.}
\label{tab:node}
\end{table}

\emph{Summing over the recursion.}
With $s_0=\ceil{\log_2 E}+1$ take
$\nu_0=s/(5\cdot8^{s_0})$ and $\nu_j=8^j\nu_0$. Then
$\nu_{s_0}=s/5<1/4$. Since each depth-$i$ node has
$O_d(n^{\nu_i})$ children, the number of nodes at depth $j$ is
$O_d(n^{\sum_{i<j}\nu_i})=O_d(n^{\nu_j/7})$ by the geometric sum.
Step~1 takes $n^{2-\nu_j/2+o(1)}$ time per node by Lemma~\ref{lem:pairs}.
Including the initial line test and the polylogarithmic number of
colorings, the worst-case time is at most
\[
 n^{3/2+o(1)}+
 \sum_{j=0}^{s_0}\left(n^{2-s+\nu_j/7+o(1)}
                           +n^{2-5\nu_j/14+o(1)}\right)
\]
and $s_0$ depends only on $d$. Both $s-\nu_{s_0}/7$ and
$5\nu_0/14=s/(14\cdot8^{s_0})$ strictly exceed
\[
 \frac{s}{16\cdot 8^{s_0}}
   = \frac{\xi^2}{2^{78}E^9 A^5\,8^{s_0}}
   \ \ge\ \frac{\xi^2}{2^{119}E^{17}d^{30}C^5}.
\]
Indeed, $8^{s_0}\le 64E^3$ and~\eqref{eq:heightparams} gives
$A^5=2^{35}C^5 E^5 d^{30}$. The constant exponent is
$78+35+6=119$, and the exponent of $E$ is $9+5+3=17$.
The strict inequalities above absorb the subpolynomial factors.
Substituting $\xi=2^{-724}$ and $E=(d!)^6$ gives
\begin{equation}\label{eq:explicit}
      \eps=\frac{2^{-1567}}{(d!)^{102}d^{30}C^5}.
\end{equation}
This proves the last row of Table~\ref{tab:cases}. For example,
$d=2$ and $C=1$ give $\eps=2^{-1699}$.
\end{proof}

\subsection{Recovering coordinates on the real RAM}\label{sec:real}

\begin{corollary}\label{cor:real}
On a real RAM with exact arithmetic, comparisons and word operations,
the conclusion of Theorem~\ref{th:alg}, with the saving in
\eqref{eq:explicit}, holds when the input consists of the coordinates
themselves under the same degree and height promises.
\end{corollary}
\begin{proof}
We recover a defining polynomial and a root index for each
coordinate $x$ in $\plog n$ time.

Let $H=n^C$ and $M=H^A$ for a sufficiently large integer $A=A(d)$.
For $0\le j\le d$ round $Mx^j$ to a nearest integer $b_j$ by binary
search. The root bound $|x|\le 1+H$ ensures that all integers have
$O(\log n)$ bits. Apply LLL~\cite{LLL} to the fixed-rank lattice
\[
 \left\{\left(a_0,\ldots,a_d,\sum_{j=0}^d a_j b_j\right):
                         (a_0,\ldots,a_d)\in\Z^{d+1}\right\}.
\]
The promised polynomial gives a nonzero lattice vector of length
$O_d(H)$, since each rounding error has magnitude at most $1/2$.
The first reduced vector has length $O_d(H)$ as well. Its first
$d+1$ entries define a nonzero polynomial $P$ with height $O_d(H)$
and $|P(x)|=O_d(H/M)$.

Let $f$ be the primitive minimal polynomial of $x$. The factor bound
gives height $O_d(H)$ for $f$. If $P(x)\ne0$, then the resultant of
$f$ and $P$ is a nonzero integer. The leading coefficient factor and
all the other factors $P(x')$ for conjugates $x'$ are bounded by
$H^{O_d(1)}$. Thus $|P(x)|\ge H^{-O_d(1)}$, a contradiction for our
choice of $A$. Isolate the distinct real roots of $P$ and locate $x$
by exact comparisons. The recovered polynomials have degree at most
$d$ and height at most $c_d n^C$ for a fixed $c_d\ge1$. Use
$N=\ceil{c_d n}$ as the common size bound in the word RAM algorithm.
Then $c_d n^C\le N^C$ and $N=O_d(n)$. We therefore retain the same
$d,C$ and the same saving~\eqref{eq:explicit}.
\end{proof}

\section{Open problems}\label{sec:scope}

Can one find three collinear points among $n$ arbitrary real points in
truly subquadratic time on the real RAM? Theorem~\ref{th:chains} has
no height restriction, but a point set can have $\Theta(n)$ convex
layers. Our arithmetic argument uses the height bound to control the
sampled determinants, the number of ideal divisors associated with each
pair, and the bit lengths of the block evaluations.

Even for fixed degree and height exponent, it would be useful to improve
the dependence of the running time on these parameters. The saving in
Theorem~\ref{th:alg} is limited by both the estimate for small
congruence classes and the recursion on common subfields. In particular,
the exponent for integer 3SUM alone does not give the exponent for
collinearity testing.

\section*{Use of computational tools}
ChatGPT (OpenAI) assisted with the exposition, proof development,
the derivation of the explicit exponents, reference checks,
and preparation of the \LaTeX{} source.

\phantomsection
\end{document}